\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Quadratic Deformations of Cohomological Hall Algebras for Tripled Quivers},pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\X}{\mathcal X}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Y}{\mathcal Y}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Gg}{\mathcal G}
\newcommand{\g}{\mathfrak g}
\newcommand{\tQ}{\widetilde Q}
\newcommand{\tW}{\widetilde W}
\newcommand{\ptau}{{}^{p}\!\tau}
\newcommand{\D}{\mathbb D}
\newcommand{\TS}{\mathrm{TS}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\JH}{JH}
\DeclareMathOperator{\BPS}{BPS}
\DeclareMathOperator{\GL}{GL}
\newcommand{\bo}{\boxtimes}
\newcommand{\coh}{\mathbb H}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\LL}{\mathfrak l}
\newcommand{\wt}{\mathfrak n}
\newcommand{\frb}{\mathfrak b}
\newcommand{\frh}{\mathfrak h}
\newcommand{\frm}{\mathfrak m}
\newcommand{\BbbH}{\mathbf H}
\newcommand{\ds}{\mathrm{d}}
\newcommand{\RR}{\mathfrak r}
\newcommand{\ga}{\widehat{\g}}
\newcommand{\extM}{\Lambda M}
\newcommand{\mom}{\mathcal J}
\newcommand{\coarse}{\mathcal M}
\newcommand{\DB}{\mathrm B}
\title{Quadratic Deformations of Cohomological\\Hall Algebras for Tripled Quivers}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For any finite quiver, we deform the canonical potential of its tripling by a diagonal quadratic form in the new loops. The resulting Bogomolny--Prasad--Sommerfield (BPS) Lie algebra is a semidirect product in which the shifted root spaces form an abelian ideal. We present the full cohomological Hall algebra and identify a splitting obstruction in Lie algebra cohomology that can be nonzero in type~$A_4$. For a fixed quiver, the parameter's zero set on BPS support classifies the Hall algebras up to isomorphism preserving dimension vectors.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Adding a quadratic form in the new loops of a tripled quiver can change the parity of its Bogomolny--Prasad--Sommerfield (BPS) classes. Davison determined exactly which classes change parity~\cite[Theorem~A]{BF} and asked how the change affects their Lie bracket~\cite[Question~4.3]{BF}. We compute the bracket and then ask how much of the answer persists under Hall multiplication. On an oriented path with three vertices, two BPS classes commute, yet taking a determinant descendant of one gives a nonzero commutator in a dimension with no BPS classes. There a change of generators restores the semidirect product relations. Adding a fourth vertex can make this impossible.

Let~$Q$ be any finite quiver, with vertices~$I=Q_0$ and arrows~$Q_1$. Loops, parallel arrows and oriented cycles are allowed. To form the tripled quiver~$\tQ$ add a distinct reverse arrow~$a^*$ for each~$a\in Q_1$ and one new loop~$\omega_i$ at each vertex. The word \emph{loop} in the spectral constructions below always refers to these new loops. For~$\mu\in\C^I$ and a dimension vector~$d\in\mathbb N^I$, where~$0\in\mathbb N$, write~$\mu(d)=\sum_i\mu_i d_i$. Compose paths from right to left and write~$[a,a^*]=aa^*-a^*a$. The two potentials, viewed up to cyclic permutation, are
\begin{equation}\label{eq:potential}
 \tW=\left(\sum_{i\in I}\omega_i\right)\sum_{a\in Q_1}[a,a^*]\,,
 \qquad \tW^\mu=\tW+\frac12\sum_{i\in I}\mu_i\omega_i^2\,.
\end{equation}
We work over~$\C$ with rational coefficients, trivial stability and no auxiliary torus. Write~$\BbbH_\mu$ for the unital critical cohomological Hall algebra of~$(\tQ,\tW^\mu)$, and~$\g_\mu=\bigoplus_{d\ne0}\g_{\mu,d}$ for its BPS Lie algebra. If~$\BPS$ denotes the BPS perverse sheaf in a nonzero dimension, we use its shift~$\BPS[-1]$ for the first perverse step~\cite[\S2.3, Theorem~2.5]{BF}. The bidegree records the dimension vector and the cohomological degree. Parity is the latter modulo two, and the shift~$[-1]$ raises that degree by one. All sums of BPS spaces run over nonzero dimension vectors.

For dimension vectors~$a,b$ of a quiver~$Q$ write
\begin{equation*}
 \chi_Q(a,b)=\sum_{i\in I}a_i b_i-\sum_{\gamma:i\to j\ \mathrm{in}\ Q_1}a_i b_j\,.
\end{equation*}
In dimensions~$a,b$ the product~$xy$ includes the twist~$(-1)^{\chi_Q(a,b)}$ of~\cite[(17), (27)]{LP}. For elements of cohomological degrees~$p,q$ we use~$[x,y]=xy-(-1)^{pq}yx$. Section~\ref{sec:lines} gives the comparison with the untwisted product.

\paragraph{The BPS bracket.}

Call~$d$ \emph{resonant} if~$\mu(d)=0$. Set~$\epsilon_d=0$ in this case and~$\epsilon_d=1$ otherwise. The undeformed BPS algebra is even, and~$\g_{\mu,d}$ has the graded dimensions of~$\g_{0,d}[-\epsilon_d]$ by~\cite[Theorem~A]{BF}. Split the undeformed algebra accordingly,
\begin{equation*}
 R=\bigoplus_{\mu(d)=0}\g_{0,d}\,,\qquad
 V=\bigoplus_{\mu(d)\ne0}\g_{0,d}\,.
\end{equation*}
By additivity, $R$ is a Lie subalgebra and~$V$ an~$R$-module for the adjoint action. Davison's question asks whether the deformed bracket is determined by these two operations. The answer is affirmative with the sign convention above.

\begin{theorem}\label{thm:main}
For every finite quiver~$Q$ and every~$\mu\in\C^I$ there is an isomorphism of Lie algebras graded by dimension vector and cohomological degree
\begin{equation}\label{eq:main}
 \g_\mu\cong R\ltimes V[-1]\,.
\end{equation}
The second summand is abelian. For~$x,y\in R$ and~$v,w\in V[-1]$, identifying the latter with their underlying vectors in~$V$, the bracket is given in terms of~$\g_0$ by
\begin{equation*}
 [(x,v),(y,w)]=([x,y],[x,w]-[y,v])\,.
\end{equation*}
\end{theorem}

Thus an iterated bracket with at most one nonresonant input agrees with its undeformed counterpart up to the indicated shift. With two or more nonresonant inputs the bracket vanishes. Indeed, at the first step where two subexpressions containing such inputs are bracketed together, both belong to the abelian ideal. Section~\ref{sec:identify} proves Theorem~\ref{thm:main}.

\paragraph{The full Hall algebra.}
Let~$u$ denote cup product with the first Chern class of the determinant of the direct sum of the vertex bundles on the representation stack. The \emph{descendants} of~$x$ are~$u^jx$ for~$j\ge0$. The operator~$u$ raises degree by two and preserves the dimension vector. At parameter zero put
\begin{equation*}
 \ga_{0,d}=\bigoplus_{j\ge0}u^j\g_{0,d}\,,\qquad
 \ga_0=\bigoplus_{d\ne0}\ga_{0,d}\subset\BbbH_0\,.
\end{equation*}
Davison proved that~$\ga_0$ is closed under the Hall commutator and that~$\BbbH_0$ is its universal enveloping algebra~\cite[Proposition~3.8]{Heis}. We use this Hall bracket throughout. Define
\begin{equation*}
 \RR=\bigoplus_{\mu(d)=0}\ga_{0,d}\,,\qquad
 M=\bigoplus_{\mu(d)\ne0}\ga_{0,d}[-1]\,.
\end{equation*}
A class of degree~$m$ in~$\g_{0,d}$ contributes a generator of degree~$m+2j+\epsilon_d$ at index~$j$. Thus~$\RR$ is an even Lie algebra and~$M$ is an odd module for it, with action~$x\cdot v$ given by the undeformed adjoint action. Write~$\extM$ for the ordinary exterior algebra on the underlying vector space of~$M$, with the induced bidegrees. Extend the action to~$\extM$ by derivations. Write~$U(\RR)$ for the universal enveloping algebra of~$\RR$. The smash product~$\extM\mathbin{\#}U(\RR)$ has vector space~$\extM\otimes U(\RR)$, the given products on the two factors and the cross relation~$xv-vx=x\cdot v$.

Let~$J=J_\mu\subset\BbbH_\mu$ be the two-sided ideal generated by the odd elements. Its associated graded algebra is~$\operatorname{gr}_J\BbbH_\mu=\bigoplus_{k\ge0}J^k/J^{k+1}$, with~$J^0=\BbbH_\mu$. We use Chevalley--Eilenberg cohomology of the ordinary Lie algebra~$\RR$ with the action above on~$\Lambda^2 M$. A cochain preserves bidegrees if its output has the sum of the input bidegrees.

\newpage
\begin{theorem}\label{thm:hall}
For every finite quiver~$Q$ and every~$\mu\in\C^I$, the algebra~$\BbbH_\mu$ admits bigraded generating subspaces identified with~$\RR$ and~$M$. There is a bidegree-preserving Lie algebra~$2$-cocycle
\begin{equation*}
 c\colon\Lambda^2\RR\longrightarrow\Lambda^2 M
\end{equation*}
such that, for~$x,y\in\RR$ and~$v,w\in M$, a complete set of relations is
\begin{equation}\label{eq:relations}
 vw+wv=0\,,\qquad xv-vx=x\cdot v\,,\qquad
 xy-yx=[x,y]_{\RR}+c(x,y)\,.
\end{equation}
The last term is evaluated by exterior multiplication inside~$\BbbH_\mu$. Each pair of output dimensions in~$c(x,y)$ has opposite nonzero evaluations. The associated graded algebra is
\begin{equation}\label{eq:smash}
 \operatorname{gr}_J\BbbH_\mu\cong\extM\mathbin{\#}U(\RR)
\end{equation}
with exterior degree equal to the ideal degree. In particular~$\BbbH_\mu/J\cong U(\RR)$.
\end{theorem}

Section~\ref{sec:transport} constructs these generators by transport from parameter zero. At index~$j$ the determinant class acts before transport. The intrinsic descendants~$u^j\g_{\mu,d}$ are formed within the deformed algebra. Section~\ref{sec:selection} proves Theorem~\ref{thm:hall} and computes the correction from the undeformed relative commutator by restriction to a diagonal followed by a Gysin map.

The correction vanishes on pairs of index-zero generators. It also vanishes for all indices if the nonzero evaluations on BPS dimensions lie in an open half-plane bounded by a line through zero, since no two can then be opposite. If there are no resonant BPS dimensions, the full algebra is exterior.

\paragraph{When does the algebra split?}
Write~$\mathcal S=\extM\mathbin{\#}U(\RR)$ for the split algebra and~$J_{\mathrm{sp}}\subset\mathcal S$ for the ideal of positive exterior degree. Can a change of generators remove~$c$? A related question, raised in~\cite[Remark~3.10]{Heis}, asks whether the intrinsic descendants form a Lie algebra. The two questions have different answers already on three vertices.

\begin{theorem}\label{thm:obs}
For the presentation in Theorem~\ref{thm:hall} the following are equivalent.
\begin{enumerate}
\item The class of~$c$ vanishes in~$H^2(\RR,\Lambda^2 M)$, computed using bidegree-preserving Chevalley--Eilenberg cochains.
\item The quotient~$\BbbH_\mu\to U(\RR)$ admits a parity-preserving algebra section.
\item $\BbbH_\mu\cong\mathcal S$ as ordinary associative algebras.
\item $\BbbH_\mu/J^3\cong\mathcal S/J_{\mathrm{sp}}^3$ as ordinary associative algebras.
\end{enumerate}
When these conditions hold, the section and the isomorphisms can be chosen bigraded.

For~$1\to2\to3$ with~$\mu=(1,-1,1)$ these conditions hold. For~$1\to2\to3\to4$ with~$\mu=(1,-1,1,-1)$ they fail. In both examples the intrinsic descendant space~$\bigoplus_{d\ne0,\ j\ge0}u^j\g_{\mu,d}$ is not closed under the graded commutator.
\end{theorem}

The exponent three is sharp. The relations~\eqref{eq:relations} and the associated graded description~\eqref{eq:smash} always give~$\BbbH_\mu/J^2\cong\mathcal S/J_{\mathrm{sp}}^2$. In Section~\ref{sec:obstruction} we use the ideal generated by the square-zero elements to compare the two algebras modulo the cubes. This ideal is intrinsic to the ordinary algebra, which also allows us to detect resonance on BPS support after forgetting cohomological degrees.

\paragraph{Dependence on the parameter.}
Let~$a_{Q,d}(q)$ be the Kac polynomial counting isomorphism classes of absolutely indecomposable representations of dimension~$d$ over the field with~$q$ elements. By~\eqref{eq:degree} below, $a_{Q,d}(1)=\dim\g_{0,d}$. The support of an algebra graded by dimension vectors is the set of vectors with a nonzero homogeneous component.

\begin{theorem}\label{thm:params}
Fix~$Q$ and parameters~$\mu,\nu\in\C^I$. The following are equivalent.
\begin{enumerate}
\item $\BbbH_\mu$ and~$\BbbH_\nu$ are isomorphic as bigraded algebras.
\item There is an algebra isomorphism~$\BbbH_\mu\to\BbbH_\nu$ preserving dimension vectors, with no condition on cohomological degrees.
\item $\BbbH_\mu/J_\mu$ and~$\BbbH_\nu/J_\nu$ have the same support.
\item The two parameters have the same resonant dimensions on BPS support, that is,
\begin{equation}\label{eq:resonances}
 \mu(d)=0\ \Longleftrightarrow\ \nu(d)=0
 \qquad\text{for every }d\text{ with }a_{Q,d}(1)>0\,.
\end{equation}
\end{enumerate}
\end{theorem}

Thus the support of a quotient determines the full bigraded algebra within this family. Section~\ref{sec:params} also recovers~\eqref{eq:resonances} from the bigraded Hilbert series. In type~$A_n$ the classes correspond to set partitions of~$n+1$ labelled points by Corollary~\ref{cor:bell}.

\paragraph{Real root directions.}
The BPS bracket also gives rank formulas for individual root spaces. Write~$(a,b)_Q=\chi_Q(a,b)+\chi_Q(b,a)$ for the symmetrized Euler form.
Use the Weyl group generated by~$d\mapsto d-(d,e_i)_Q e_i$ at vertices~$i$ without original loops, where~$e_i$ are the coordinate vectors. A positive real root is a nonnegative vector in the orbit of such an~$e_i$. Write~$\operatorname{ad}X$ for the operator~$Y\mapsto[X,Y]$.

\begin{theorem}\label{thm:strings}
Let~$\alpha$ be a positive real root, $0\ne X\in\g_{\mu,\alpha}$, and~$0\ne\beta\in\mathbb N^I$. Put~$m=(\alpha,\beta)_Q$. Then
\begin{equation}\label{eq:max}
 \dim[\g_{\mu,\alpha},\g_{\mu,\beta}]
 =
 \begin{cases}
 \min\{a_{Q,\beta}(1),a_{Q,\beta+\alpha}(1)\}
       &\text{if }\mu(\alpha)\mu(\beta)=0\,,\\
 0     &\text{otherwise.}
 \end{cases}
\end{equation}
If~$\mu(\alpha)=0$, for each integer~$k\ge1$ the map
\begin{equation}\label{eq:powers}
 (\operatorname{ad}X)^k\colon\g_{\mu,\beta}\longrightarrow\g_{\mu,\beta+k\alpha}
\end{equation}
is injective for~$m\le-k$ and surjective for~$m\ge-k$ in each cohomological degree. It is an isomorphism when~$m=-k$. If~$\mu(\alpha)\ne0$, then~$(\operatorname{ad}X)^k$ vanishes on~$\g_\mu$ for every~$k\ge2$.
\end{theorem}

For instance, on the three-arrow Kronecker quiver with~$\mu=(0,1)$, taking brackets with a fixed nonzero vector of dimension~$(1,0)$ acts along the dimensions~$(j,1)$. The three successive maps starting at~$j=0$ have ranks~$1,3,1$. Section~\ref{sec:finish} proves Theorem~\ref{thm:strings} and computes this example for any number of arrows.

\paragraph{Finite and affine types.}
For an orientation of a finite ADE diagram or its untwisted affine extension, including~$A_1^{(1)}$, write~$\Phi^+$ for the positive roots. In affine type let~$\delta$ be the primitive positive null root and~$r=|I|-1$. The imaginary positive roots are the~$n\delta$ with~$n\ge1$.

\begin{corollary}\label{thm:ranks}
Let~$Q$ be of finite or untwisted affine ADE type. If~$\alpha,\beta$ and~$\gamma=\alpha+\beta$ lie in~$\Phi^+$, then
\begin{equation}\label{eq:rank}
 \dim [\g_{\mu,\alpha},\g_{\mu,\beta}]
 =
 \begin{cases}
  1 & \text{if at least one input is real and }\mu(\alpha)\mu(\beta)=0\,,\\
  0 & \text{otherwise.}
 \end{cases}
\end{equation}
In particular, if~$\mu(\alpha)=0$ and~$\gamma$ is real, then
\begin{equation*}
 [\g_{\mu,\alpha},\g_{\mu,\beta}]=\g_{\mu,\gamma}\,.
\end{equation*}
In finite type this equality holds for every such pair with~$\mu(\alpha)=0$. For imaginary~$\gamma$ the target has dimension~$r+1$, so equality always fails.
\end{corollary}

The two conditions in~\eqref{eq:rank} may hold on different inputs. For example, if~$\mu(\delta)=0$, then~$[\g_{\mu,n\delta},\g_{\mu,\beta}]=\g_{\mu,\beta+n\delta}$ for every~$n\ge1$ and positive real~$\beta$, even when~$\mu(\beta)\ne0$.

\paragraph{Two obstructions in affine type.}
Take~$A_2^{(1)}$ with vertices~$0,1,2$, so~$\delta=(1,1,1)$. For~$\mu=(0,1,0)$ take~$\alpha=e_0$ and~$\beta=e_1+e_2$, where~$e_i$ are the simple roots. Both inputs are real, $\mu(\alpha)=0$ and~$\gamma=\delta$. Two lines give a one-dimensional image in a three-dimensional target. Even nonvanishing fails for~$\alpha=\delta$, $\beta=2\delta$ and~$\mu=0$. The two Cartan modes commute and the extra generators are central. Section~\ref{sec:finish} derives the rank formula from the loop realization.

\paragraph{Relation to previous work.}
Davison establishes the Lie algebra description for zero and generic parameters~\cite[Proposition~4.4]{BF}. Theorem~\ref{thm:main} answers~\cite[Question~4.3]{BF} for arbitrary parameters using the Euler twist and Koszul symmetry specified above. This is a statement about the graded Lie algebra on cohomology. It does not assert an isomorphism of mixed Hodge modules.

Hennecart and Jindal compare enveloping algebras for deformations by potentials on the doubled quiver~\cite[\S6.4, Corollary~6.11 and Remark~2]{HJ}. The new loops in~\eqref{eq:potential} occur only after tripling, so the quadratic terms considered here lie outside that setup. For the undeformed preprojective algebra they also describe a current algebra on passing to the associated graded for the less perverse filtration~\cite[Theorem~5.7 and Corollary~5.10]{HJ}. Our filtration in~\eqref{eq:smash} counts odd generators and retains the Hall bracket of the resonant part of~$\ga_0$. Numbered references to works with an arXiv version in the bibliography refer to that version.

\paragraph{Proof strategy.}
Record the loop spectra and the cubic trace separately. In Sections~\ref{sec:comparison} and~\ref{sec:products} this gives a comparison map compatible with Hall multiplication. Deformed dimensional reduction makes the map invertible on ordinary cohomology. The transported BPS classes have a bracket that can be computed on the diagonal of two scalar lines. The difficulty is to identify this Lie algebra with the intrinsic first perverse step. The spectral map can have positive-dimensional fibres even on the critical locus.

We use two Poincar\'e--Birkhoff--Witt (PBW) decompositions of the Hall algebra, one intrinsic and one transported. Section~\ref{sec:detect} shows that a resonant BPS class can be detected on any prescribed nonzero mean-trace fibre. This excludes products containing a resonant factor in the intrinsic expansion of a transported BPS class. All other products disappear modulo~$J^2$. A lowering operator then separates the first step from its higher descendants. This gives the Lie algebra comparison in Sections~\ref{sec:transport} and~\ref{sec:identify} and the root-string applications in Section~\ref{sec:finish}.

For the full Hall algebra the decisive step is to bound the number of factors in a commutator. Disjoint spectra allow the determinant classes on the ends of an extension to be recovered from the middle term. A parity argument turns the resulting local vanishing into a global statement. The codimension of the small diagonal then forces every correction to have exactly two odd factors. We use this bound to test for a section modulo~$J^3$ and to compare the corrections for different parameters by a simultaneous change of coordinates on two scalar lines.

\section{Root spaces over the loop spectra}\label{sec:lines}

When~$\omega_i=z\,\mathrm{id}$ at every vertex of a representation of dimension~$d$, the quadratic term contributes~$\mu(d)z^2/2$ to the trace of the potential. To use this observation in a Hall product we need to retain the spectra of both ends of an extension. We therefore record the entire multiset of eigenvalues at each vertex.

\paragraph{Hall conventions.}
We work on complex varieties and quotient stacks with rational constructible complexes in the classical topology. All sheaf operations are derived. We write~$\coh$ for ordinary hypercohomology in all degrees and~$\bo$ for the external tensor product. For a function~$g$, let~$\phi_g$ denote unshifted vanishing cycles at zero. We use the perverse-exact functor~$\Phi_g=\phi_g[-1]$ and extend its output by zero to the ambient space. Thus~$\Phi_0$ is the identity. The symbol~$\Q_X$ denotes the constant sheaf on~$X$.

For~$d\ne0$, let~$\Rep_d(\tQ)$ be the affine space of arrow matrices on the vertex spaces~$\C^{d_i}$. The change-of-basis group, the representation stack and the affine quotient are
\begin{equation*}
 G_d=\prod_{i\in I}\GL_{d_i}(\C)\,,\qquad
 \X_d=[\Rep_d(\tQ)/G_d]\,,\qquad \coarse_d=\Rep_d(\tQ)/\!/G_d\,.
\end{equation*}
The Jordan--H\"older morphism~$\JH_d\colon\X_d\to \coarse_d$ records the semisimplification. The stack dimension is~$n_d=-\chi_{\tQ}(d,d)=2\sum_{a:i\to j\ \mathrm{in}\ Q_1}d_i d_j$. Put~$C_d=\Q_{\X_d}[n_d]$ and let~$f_d=\Tr(\tW)_d$ be the trace of the cubic potential. The coefficients of the loop characteristic polynomials are invariant under change of basis, so the spectral map factors as
\begin{equation*}
 r_d\colon\X_d\xrightarrow{\JH_d}\coarse_d\xrightarrow{\bar r_d}S_d
   =\prod_{i\in I}\Sym^{d_i}\A^1\,.
\end{equation*}
Here~$\A^1$ is the complex affine line and~$\Sym^{d_i}\A^1$ parametrizes unordered multisets of size~$d_i$. For~$s=(s_i)_{i\in I}\in S_d$ set, counting multiplicities,
\begin{equation}\label{eq:q}
 q_d(s)=\frac12\sum_{i\in I}\mu_i\sum_{z\in s_i}z^2\,,
 \qquad F_{\mu,d}=f_d+q_d\circ r_d=\Tr(\tW^\mu)_d\,.
\end{equation}
We use the relative Hall complex and its image over~$S_d$,
\begin{equation}\label{eq:hall}
 \HH_{\mu,d}=\JH_{d*}\Phi_{F_{\mu,d}}C_d\,,
 \qquad A_{\mu,d}=\bar r_{d*}\HH_{\mu,d}=r_{d*}\Phi_{F_{\mu,d}}C_d\,.
\end{equation}

\paragraph{The sign and the first perverse step.}
Let~$\diamond$ denote the product in~\cite[(19)]{BF} before the Euler sign. For homogeneous elements~$x,y$ of dimensions~$a,b$ and cohomological degrees~$p,q$, respectively, our conventions give
\begin{equation*}
 [x,y]=(-1)^{\chi_Q(a,b)}
 \bigl(x\diamond y-(-1)^{pq+\chi_{\tQ}(a,b)}y\diamond x\bigr)\,.
\end{equation*}
Indeed the new loops cancel the vertex term in~$\chi_{\tQ}$, so~$\chi_{\tQ}(a,b)\equiv\chi_Q(a,b)+\chi_Q(b,a)\pmod 2$. This explains the choice of twist in~\cite[(13), (17), (27)]{LP}. The diagonal~$\chi_{\tQ}(a,a)$ is even, but the cross term is odd for two distinct vertices joined by a single edge. Two bilinear sign exponents with the same symmetrization modulo two differ by a symmetric form modulo two. Changing between them therefore rescales both terms of a given bracket by the same sign.

Write~$\ptau_{\le j}$ for perverse truncation through degree~$j$. For~$d\ne0$ set
\begin{equation}\label{eq:step}
 P_{\mu,d}=\ptau_{\le1}\HH_{\mu,d}\,,\qquad
 \Pp_{\mu,d}=\bar r_{d*}P_{\mu,d}\,,\qquad
 \g_{\mu,d}=\coh(S_d,\Pp_{\mu,d})\,.
\end{equation}
Since~$\tQ$ is symmetric, $P_{\mu,d}$ is the BPS perverse sheaf shifted by~$[-1]$, with split inclusion into~$\HH_{\mu,d}$ and no lower perverse terms~\cite[(18)--(23)]{LP}. Denote the pushed inclusion by~$\iota_{\mu,d}\colon\Pp_{\mu,d}\to A_{\mu,d}$. In~\eqref{eq:step} it is essential that we truncate on~$\coarse_d$ before pushing to~$S_d$. The split inclusion embeds~$\g_{\mu,d}$ in the cohomology of the full complex. Thus~$\BbbH_{\mu,d}=\coh(S_d,A_{\mu,d})$ for~$d\ne0$, while~$\BbbH_{\mu,0}=\Q$ is spanned by the unit. For~$U\subset S_d$, restriction of a Hall class to~$U$ means its image in~$\coh(U,A_{\mu,d}|_U)$.

\paragraph{Undeformed support and the grading.}
Let~$\delta_d\colon\A^1\hookrightarrow S_d$ put~$d_i$ copies of a common scalar at each vertex~$i$. The preprojective coarse space parametrizes semisimple representations of the doubled quiver satisfying~$\sum_a[a,a^*]=0$. By Davison's support and translation result~\cite[Lemma~2.7]{BF}, the undeformed BPS sheaf is an exterior product on the preprojective coarse space times the scalar line, extended along the scalar-loop embedding. The factor on the line is~$\Q_{\A^1}[1]$, whose shift cancels the Lie shift~$[-1]$. The spectral map on this support is projection to the line followed by~$\delta_d$. Thus
\begin{equation}\label{eq:constant}
 \Pp_{0,d}\cong\delta_{d*}\Q_{\A^1}\otimes\g_{0,d}\,.
\end{equation}
Here and below graded vector spaces are complexes with zero differential. We take ordinary sections in the preprojective direction and use the contractibility of the line to identify the coefficient with~$\g_{0,d}$.

For our twist the undeformed Lie algebra in finite ADE type is the negative nilpotent Lie algebra~$\wt_Q^-$ of the Dynkin diagram, with dimension vector~$d$ corresponding to weight~$-d$. In untwisted affine ADE type it is
\begin{equation}\label{eq:aff}
 \g_0\cong \wt_Q^-\oplus\bigoplus_{n\ge1}\Q c_n\,,
 \qquad \deg c_n=-2\,,\qquad \operatorname{dimvec}(c_n)=n\delta\,.
\end{equation}
Here~$\operatorname{dimvec}$ records the dimension vector. The summand~$\wt_Q^-$ lies in degree zero and the~$c_n$ are central. These facts follow from~\cite[Definition~4.2, (40), Theorem~6.6 and Proposition~7.3]{LP}. In finite type, concentration in degree zero also follows from~\cite[(44)--(46)]{LP} and the Dynkin classification, with Kac polynomial one on each positive root and zero elsewhere.

Recall that~$\epsilon_d$ records whether~$\mu(d)$ is nonzero. Comparing~\cite[Theorem~A, (14) and (25)]{BF} for~$\mu$ and~$0$ gives
\begin{equation}\label{eq:degree}
 \g_{\mu,d}\cong\g_{0,d}[-\epsilon_d]\qquad\text{as graded vector spaces.}
\end{equation}
More precisely, for each~$i\ge0$ the coefficient of~$q^i$ in~$a_{Q,d}(q)$ is the multiplicity of degree~$\epsilon_d-2i$ in~$\g_{\mu,d}$, and these are all degrees. In particular the undeformed algebra is even for every~$Q$, and~$\dim\g_{\mu,d}=a_{Q,d}(1)$. Each positive real root contributes one line of degree~$\epsilon_d$, as also follows from the reflection isomorphisms in~\cite[Corollary~8.5]{DHS} applied to a loopless vertex. In affine ADE type~$d=n\delta$ contributes~$r$ lines of degree~$\epsilon_d$ and one of degree~$\epsilon_d-2$ by~\cite[(108)]{LP}.

\section{Comparison over the spectra}\label{sec:comparison}

A comparison of Hall products must commute with the maps of the extension correspondence. We obtain such a map by recording the value of~$f_d$ as an extra coordinate~$t$. Rescaling the reverse arrows multiplies~$t$ by the same scalar and fixes~$S_d$. This permits us to separate the operations of taking cycles in~$t$ and in~$q_d$.

\paragraph{Sheaf conventions.}
We use the usual six operations, with~$\D$ denoting Verdier duality. For a map~$l\colon X\to Y$ and a function~$g$ on~$Y$, the comparison between taking cycles before and after direct image is the exchange morphism
\begin{equation}\label{eq:exchange}
 \Phi_g l_*\longrightarrow l_*\Phi_{g\circ l}\,.
\end{equation}
It is natural in coefficients, compatible with composition and invertible for proper~$l$. We also use smooth pullback for cycles and their natural commutation with duality~\cite[Proposition~2.13]{DM}, \cite[Theorem~3.1]{Dual}. Section~\ref{sec:products} describes~\eqref{eq:exchange} by supports. On quotient stacks we use these operations equivariantly, with smooth descent. In particular, ordinary direct images are taken in the bounded-below category with constructible cohomology in each degree. One can check the exchange constructions on a smooth simplicial presentation, taking direct images termwise and totalizing. For bounded-below coefficients only finitely many simplicial degrees contribute in any fixed degree. On fixed varieties, isomorphism checks for cycles reduce to bounded perverse windows by exactness. For compactly supported direct images one uses the dual bounds. In the next lemma scaling means the action~$(s,t)\mapsto(s,\lambda t)$ for~$\lambda\in\C^*$.

\begin{lemma}\label{lem:conic}
Let~$S$ be a complex variety and let~$K$ on~$S\times\A^1_t$ be equivariant for weight-one scaling of~$t$ alone. For a regular function~$b$ on~$S$ and the zero section~$i$, set~$V_bK=i^*\Phi_{t+b}K$. There is an isomorphism
\begin{equation}\label{eq:conic}
 V_bK\xrightarrow{\ \sim\ }\Phi_b V_0K
\end{equation}
natural for equivariant morphisms. On~$i_*L$ for a complex~$L$ on~$S$ with trivial scaling action this is the identity under proper exchange. It commutes with finite direct image in~$S$ when~$b$ comes from the target.
\end{lemma}
\begin{proof}
Let~$p$ be the projection to~$S$, $j$ the open inclusion of~$t\ne0$, and~$\pi=pj$. Equivariance identifies~$j^*K$ with~$\pi^*(K|_{t=1})$. In particular, the cycles for~$t+b$ vanish off~$t=0$, since there~$t+b$ is locally a product coordinate. Translation in~$t$ shows that~$\Phi_{t+b}$ annihilates every pullback~$p^*L$ on the entire product.

Form the counit triangle
\begin{equation*}
 p^*p_*K\longrightarrow K\longrightarrow PK\longrightarrow p^*p_*K[1]\,.
\end{equation*}
As~$p_*p^*=\mathrm{id}$, we have~$p_*PK=0$. For every~$L$ with~$p_*L=0$, adjunction gives~$\Hom(PK,L)=\Hom(K,L)$ by precomposition. This characterizes~$PK$ functorially. It inherits equivariance because the construction commutes with pullback to the product with~$\C^*$ and with the scaling isomorphism there.

For any complex~$L$ on~$S$, apply~$p_*$ to the localization triangle for~$p^*L$. The restriction~$p_*p^*L\to p_*i_*L$ is the identity on~$L$, so~$p_*j_!\pi^*L=0$. Taking~$L=K|_{t=1}$ in this vanishing and localizing~$K$ now gives~$p_*K\simeq i^*K$ by restriction. Hence~$i^*PK=0$, and~$PK=j_!\pi^*T$ with~$T=PK|_{t=1}$. Localization for~$p^*T$ gives the second arrow in
\begin{equation*}
 K\longrightarrow PK\longleftarrow i_*T[-1]\,.
\end{equation*}
Both cones are pulled back from~$S$, so~$V_b$ and~$\Phi_b V_0$ invert both arrows. On the right these functors agree by proper exchange. This gives~\eqref{eq:conic}. For~$K=i_*L$ the counit triangle is the rotated localization triangle for~$p^*L$, so the same boundary occurs in both identifications and cancels. Finite direct images commute with the construction by proper base change, composition and proper exchange.
\end{proof}

\paragraph{The graph of the trace.}
Fix~$d\ne0$ and use~\eqref{eq:q} and~\eqref{eq:hall}. Until~\eqref{eq:theta} we suppress the dimension subscript on~$\X_d,S_d,r_d,f_d,q_d,C_d$ and~$A_{\mu,d}$. Put~$h=(r,f)\colon\X\to S\times\A^1_t$ and~$K=K_d=h_*C$. The reverse-arrow scaling makes~$K$ equivariant as in Lemma~\ref{lem:conic}. We use the exchange map
\begin{equation}\label{eq:lambda}
 \lambda_q\colon V_q K\longrightarrow A_{\mu}=r_*\Phi_{f+q\circ r}C\,.
\end{equation}
Indeed both sides of~\eqref{eq:exchange} for~$l=h$ and~$g=t+q$ are supported on~$t=0$. For the right side, differentiation in the reverse arrows forces the coefficients of~$f$ in those arrows to vanish, whence~$f=0$. Restriction to the zero section gives~\eqref{eq:lambda}.

\begin{proposition}\label{prop:exchange}
For any~$\mu$, the map~$\lambda_q$ induces an isomorphism on ordinary hypercohomology over~$S$. For the undeformed potential, $\lambda_0$ is an isomorphism of complexes on~$S$.
\end{proposition}

\begin{proof}
The map~$h$ need not be proper. We change coefficients to reduce the exchange to a locus on which~$f=0$. Dimensional reduction controls the effect of this change after taking sections.

\emph{The coefficient map.}
Let~$\B$ be the stack obtained by forgetting reverse arrows. The projection~$\X\to\B$ is a vector bundle. Its fibrewise linear function~$f$ has zero coefficient locus~$\Z\subset\B$, the locus where the original arrows intertwine the loops. Put~$k\colon\Y=\X|_{\Z}\hookrightarrow\X$. Dualizing restriction gives
\begin{equation}\label{eq:aux}
 \Gg=\D(k_*\Q_{\Y})[-n_d]\longrightarrow \D\Q_{\X}[-n_d]=C\,.
\end{equation}
We compare~\eqref{eq:lambda} for these two coefficients by naturality. For~$\Gg$ the support condition holds because~$f|_{\Y}=0$.

First consider the source of~\eqref{eq:lambda}. Let~$j\colon\X\setminus\Y\hookrightarrow\X$ be the open immersion. Dualizing the localization triangle for~$\Q_\X$ and using smoothness of~$\X$ and its open substack gives a triangle
\begin{equation*}
 \Gg\longrightarrow C\longrightarrow j_*\Q_{\X\setminus\Y}[n_d]\longrightarrow\Gg[1]\,.
\end{equation*}
Off~$\Y$ the coefficient of the linear function on each reverse-arrow fibre is nonzero. Thus the projection together with~$f$ gives a locally trivial affine hyperplane bundle over~$(\B\setminus\Z)\times\A^1_t$. Its fibres are contractible, so the ordinary direct image of the constant sheaf is constant. The remaining map to~$S\times\A^1_t$ is a product with the identity on the line. By smooth base change the cone of~$h_*\Gg\to h_*C$ is therefore pulled back from~$S$. Translation in~$t$ shows that~$\Phi_{t+q}$ kills this cone. Hence the change of coefficients induces an isomorphism on the source over~$S$.

On the target put~$F=f+q\circ r$ and let~$\ell$ forget the reverse arrows and the new loops. We check the map~$\ell_*\Phi_F\Gg\to\ell_*\Phi_F C$ on the representation atlas of the original quiver. The forgetful map is representable. Smooth base change identifies the comparison on this atlas with the corresponding one for varieties, up to a common shift. By Verdier duality and proper exchange for~$k$, its dual is, up to shift, the compact direct image by~$\ell$ of the restriction
\begin{equation}\label{eq:restrict}
 \Phi_F\Q_{\X}\longrightarrow k_*\Phi_{F|_{\Y}}\Q_{\Y}\,.
\end{equation}
Deformed dimensional reduction~\cite[Theorem~1.3, (9), (12)]{DP}, in the equivariant form of~\cite[Theorem~3.1, (28)--(30)]{BF}, makes the compact direct image of~\eqref{eq:restrict} an isomorphism. The original arrows have weight zero, the new loops and reverse arrows have weight one, and~$F$ has weight two and is affine linear in the reverse arrows. Dualizing back and descending from the atlas proves the comparison after~$\ell_*$. Ordinary sections now give the required isomorphism. When~$q=0$ we can instead forget just the reverse arrows. Give them weight one and all other arrows weight zero, so~$f$ has weight one. The same argument gives the isomorphism over~$\B$ and hence over~$S$, since the spectral map factors through~$\B$. 

\emph{Exchange for the auxiliary coefficients.}
On~$\Y$ the map~$h$ factors as
\begin{equation*}
 \Y\longrightarrow\Z\xrightarrow{\,a\,} S\xrightarrow{\,i\,}S\times\A^1_t\,.
\end{equation*}
The embeddings~$k$ and~$i$ are proper. For the vector bundle~$e\colon\Y\to\Z$ of rank~$m_e$, the coefficient on~$\Y$ is~$e^*L$ with~$L=\D\Q_\Z[2m_e-n_d]$. Since~$e_*e^*$ is the identity, smooth pullback gives exchange for this coefficient. It remains to treat~$a$ with coefficient~$L$. Factor~$a=p\pi$ through the affine quotient~$\pi\colon\Z\to N_0$ of the commuting locus. Thus~$N_0$ is the spectrum of the ring of invariant functions on its representation variety. Here~$p\colon N_0\to S$ forgets the original arrows. We separate the two maps because~$Q$ may have cycles.

\emph{Exchange for~$\pi$.}
We use the framed approximation argument for semisimplification~\cite[Remark~3.10, the discussion after (52) and \S4.1]{DM} on the commuting locus of~\cite[(32)]{BF}. It gives exchange for~$\pi$ with any bounded constructible coefficients~$L$ on~$\Z$ and the function~$q\circ p$. For completeness, add~$N$ framing vectors at each vertex and require them to generate the representation. Write~$p_N$ for the smooth forgetful map from the open stack of generating frames to~$\Z$. An automorphism fixing a generating frame is the identity. The composite~$\pi p_N$ is proper by closed restriction of the framed quiver morphism in~\cite[\S4.1]{DM}. Indeed the commuting equations are invariant closed conditions, and simultaneous scalar changes of basis show that the framings add no invariants to the affine quotient.

We check that the unit~$L\to p_{N*}p_N^*L$ is an isomorphism through any fixed degree for large~$N$, including for singular~$\Z$. On a fixed smooth atlas of~$\Z$ the framing space is open in a vector bundle of rank~$R_N=N\sum_i d_i$. The complement has fibre dimension at most~$R_N-c_N$, where~$c_N=N-\max_i d_i+1$, by the determinantal codimension for nonspanning frames. Indeed, spanning at every vertex suffices for generation.

On this atlas let~$m$ be its dimension and let~$k_0$ bound the cohomological degrees of~$\D L$ above, with~$L$ now pulled back to the atlas. Localization, compact base change and the fibre dimension bound show that the cone of
\begin{equation*}
 p_{N!}p_N^*\D L[2R_N]\longrightarrow\D L
\end{equation*}
has degrees at most~$k_0-2c_N$. Here the cone is the compact direct image of the restriction to the complement of the generating frames, with the same shift. Duality on the atlas, whose dualizing complex has no terms below~$-2m$, gives a lower bound~$2c_N-2m-k_0-1$ for the cone of the unit. The bound tends to infinity. Apply the same argument to~$\Phi_{q\circ a}L$. Ordinary direct image preserves growing lower bounds, and cycles on the fixed base have finite cohomological amplitude. By naturality of~\eqref{eq:exchange} in the unit, proper exchange for~$\pi p_N$ and smooth pullback along~$p_N$ thus give exchange for~$\pi$ in every degree.

\emph{Exchange for~$p$.}
Let~$L$ now be the shifted dualizing complex and~$T=\pi_*L$. Scaling the original arrows, including any original loops, with weight one and keeping the new loops fixed preserves the commuting equations. The complex~$T$ is equivariant for this action, by equivariance of the dualizing complex and of~$\pi$. The coordinate ring of~$N_0$ is nonnegatively graded. Its degree-zero part is precisely~$\mathcal O(S)$, since setting all original arrows to zero leaves the new loops unrestricted and their invariants are generated by the characteristic coefficients. This defines a fixed section~$s\colon S\to N_0$.

We give the relative contraction argument. For any bounded-below complex~$E$ on~$N_0$ in the classical topology which is conic under positive real scaling, restriction gives
\begin{equation}\label{eq:contract}
 p_*E\xrightarrow{\ \sim\ }s^*E\,.
\end{equation}
Indeed choose homogeneous generators~$x_i$ of positive weights~$w_i$ over~$\mathcal O(S)$ and a common multiple~$m$ of those weights. Put~$\rho=(\sum_i|x_i|^{2m/w_i})^{1/(2m)}$, taking zero if there are no such generators. The map~$(p,\rho)$ to~$S\times[0,\infty)$ is proper by the closed embedding given by the generators. Over the open ray, scaling by the inverse radius identifies the source with the radius-one locus times the open ray. Conicity therefore makes the direct image of~$E$ a pullback from~$S$. The extension by zero of that pullback has zero ordinary direct image to~$S$, by localization for its constant extension along the closed ray. Proper base change at radius zero proves~\eqref{eq:contract}. The same proof works over the closed subspace~$q^{-1}(0)$.

For a function~$g$ let~$D_g=\{\operatorname{Re}g\le0\}$, let~$i_g$ include its zero fibre, and let~$R\Gamma_{D_g}$ denote local cohomology with support in~$D_g$. On that fibre we use the description~$\Phi_g=i_g^*R\Gamma_{D_g}$ of~\cite[\S1]{TS}. Put~$D=D_q$. The complex~$E=R\Gamma_{p^{-1}D}T$ of local cohomology is conic by localization, since the support condition is invariant. For~$i_0=i_q\colon q^{-1}(0)\hookrightarrow S$ let~$p_0$ be the restriction of~$p$ over~$q^{-1}(0)$ and~$i'_0$ the corresponding inclusion upstairs. Exchange for~$p$ on~$T$ is the map
\begin{equation*}
 i_0^*p_*E\longrightarrow p_{0*}(i'_0)^*E
\end{equation*}
on the zero fibre, using~$R\Gamma_D p_*T=p_*E$. By~\eqref{eq:contract} on both bases, restriction to the fixed section identifies both sides with~$i_0^*s^*E$. The displayed map becomes the identity by pasting the restriction squares. This proves exchange for~$p$ and hence for~$a$ on the required coefficients.

This proves that~$\lambda_q$ for~$\Gg$ is invertible over~$S$. The two coefficient comparisons now prove the proposition.
\end{proof}

Restoring the subscript~$d$, combine Proposition~\ref{prop:exchange} with Lemma~\ref{lem:conic} to obtain
\begin{equation}\label{eq:theta}
 \Theta_d\colon\Phi_{q_d} A_{0,d}
 \xrightarrow{\ \Phi_{q_d}(\lambda_0^{-1})\ }\Phi_{q_d}V_0K_d
 \xrightarrow{\ \sim\ }V_{q_d}K_d
 \xrightarrow{\ \lambda_{q_d}\ }A_{\mu,d}\,.
\end{equation}
Only the undeformed exchange is inverted on the base. The composite is an isomorphism on ordinary hypercohomology.

\section{Compatibility with Hall multiplication}\label{sec:products}

The trace on a block triangular representation is the sum of the traces on its diagonal blocks. We use a single trace coordinate for a pair of representations, even before forming extensions. This allows us to check the correspondence and the Thom--Sebastiani isomorphism separately.

For nonzero dimension vectors~$a,b$ write~$d=a+b$ and let~$\sigma\colon S_a\times S_b\to S_d$ add divisors at each vertex. It is finite, being induced by inclusions of finite permutation groups. For complexes on these bases put~$L\star L'=\sigma_*(L\bo L')$. Write~$g\boxplus g'$ for the sum of functions on a product. We apply Thom--Sebastiani when each function, together with its coefficients, is locally a product over nonzero values. At a point where one value is nonzero the sum is then a local product coordinate. Its cycles are consequently supported on the product of the two zero fibres. Since~$q_d\circ\sigma=q_a\boxplus q_b$, Thom--Sebastiani and proper exchange give, under this hypothesis,
\begin{equation}\label{eq:ts}
 (\Phi_{q_a}L)\star(\Phi_{q_b}L')\xrightarrow{\ \sim\ }\Phi_{q_d}(L\star L')\,.
\end{equation}
For~$F_{\mu,d}$ use the scaling of the original arrows, reverse arrows and new loops with weights~$(1,1,2)$. It gives the function weight four. For~$q_d$ with coefficients~$A_{0,d}$ use weights~$(1,-3,2)$, which fix~$f_d$ and give~$q_d$ weight four. In each case the coefficients are equivariant, and a local fourth root of the function value gives the required product over~$\C^*$.

Write~$m_\mu\colon A_{\mu,a}\star A_{\mu,b}\to A_{\mu,d}$ for the relative product of~\eqref{eq:hall} pushed to spectra, with the sign of Section~\ref{sec:lines}. On hypercohomology this is the Hall multiplication.

\begin{proposition}\label{prop:product}
Under~\eqref{eq:ts}, for every ordered pair~$(a,b)$ and every~$\mu$ one has
\begin{equation}\label{eq:product}
 \Theta_d\circ\Phi_{q_d}(m_0)=m_\mu\circ(\Theta_a\star\Theta_b)\,.
\end{equation}
\end{proposition}
\begin{proof}
On~$\X_a\times\X_b$ use the graph map~$(r_a\times r_b,f_a\boxplus f_b)$ over~$S_a\times S_b$ and coefficients~$C_a\bo C_b$. Write~$A_{\mu,(a,b)}$ for the direct image by~$r_a\times r_b$ after cycles for~$F_{\mu,a}\boxplus F_{\mu,b}$. Construction~\eqref{eq:theta} gives
\begin{equation*}
 \Theta_{(a,b)}\colon \Phi_{q_a\boxplus q_b}A_{0,(a,b)}\longrightarrow A_{\mu,(a,b)}\,.
\end{equation*}
Indeed Proposition~\ref{prop:exchange} applies to the disjoint union of two quivers with independent groups. The construction commutes with the subsequent finite direct image along~$\sigma$ by Lemma~\ref{lem:conic} and proper exchange.

\emph{The extension correspondence.}
Let~$\mathcal E$ be the stack of short exact sequences with subobject of dimension~$a$ and quotient of dimension~$b$. Let~$\pi_{\mathrm e}\colon\mathcal E\to\X_a\times\X_b$ record the ends and~$\pi_{\mathrm m}\colon\mathcal E\to\X_d$ the middle term. Fixing the ends leaves a space of off-diagonal arrow blocks modulo changes of splitting, so~$\pi_{\mathrm e}$ is smooth. After pullback to the representation atlas, the subrepresentation conditions cut out a closed subset of the product of that atlas with the vertex Grassmannians, proving properness of~$\pi_{\mathrm m}$. With~$s=n_a+n_b$ one has
\begin{equation*}
 2\dim\mathcal E=s+n_d\,.
\end{equation*}
In fact the off-diagonal arrow blocks minus the off-diagonal changes of basis contribute~$-\chi_{\tQ}(b,a)$ to~$\dim\mathcal E-s$, and~$\chi_{\tQ}$ is symmetric. The unit along~$\pi_{\mathrm e}$ pulls the coefficients on the ends back to~$\Q_{\mathcal E}[s]$. Dualizing the unit~$C_d\to\pi_{\mathrm m*}\Q_{\mathcal E}[n_d]$ gives the integration map~$\pi_{\mathrm m*}\Q_{\mathcal E}[s]\to C_d$, since~$2\dim\mathcal E-n_d=s$.

After spectral addition the two graph maps agree on~$\mathcal E$. Push the unit and integration forward to~$S_d\times\A^1_t$ to obtain the Hall arrow from the pair graph complex to the middle graph complex before taking cycles. This arrow is equivariant under simultaneous reverse-arrow scaling. Let~$K_{\mathrm{pair}}$ be the pair graph complex after spectral addition, and call the resulting arrow~$U\colon K_{\mathrm{pair}}\to K_d$. Write~$U_\mu\colon\sigma_*A_{\mu,(a,b)}\to A_{\mu,d}$ for the same correspondence on critical complexes, with the Euler twist included in both~$U$ and~$U_\mu$. The equality to check for either potential is
\begin{equation*}
 \lambda_{q_d}\circ V_{q_d}(U)
 = U_\mu\circ\sigma_*\lambda_{q_a\boxplus q_b}
 \quad\text{on }V_{q_d}K_{\mathrm{pair}}\,.
\end{equation*}
For the unit, factor exchange for the composite through exchange for~$\pi_{\mathrm e}$. Under smooth pullback for cycles, the adjoint of the resulting map on the ends is the identity on their pullback. Indeed restriction to the zero fibre and local cohomology with the pulled-back support both commute with smooth pullback. Thus the map is the adjunction unit. For integration, factor exchange through the proper isomorphism for~$\pi_{\mathrm m}$ and use naturality in the integration map. These are precisely the two operations defining the critical correspondence in~\cite[\S2.3, (19)]{BF}. Applying naturality of~\eqref{eq:conic} between the two squares shows that~$\sigma_*\Theta_{(a,b)}$ and~$\Theta_d$ intertwine these correspondences. The twist multiplies both arrows by the same sign.

\emph{The two inputs.}
Let~$\TS_\mu\colon A_{\mu,a}\bo A_{\mu,b}\to A_{\mu,(a,b)}$ be Thom--Sebastiani on the stacks followed by direct image, using K\"unneth. Denote the analogous map for~$q_a,q_b$ on the bases by~$\TS_q$. Since~$m_\mu=U_\mu\circ\sigma_*\TS_\mu$, it remains to check
\begin{equation}\label{eq:pair}
 \Theta_{(a,b)}\circ\Phi_{q_a\boxplus q_b}(\TS_0)\circ\TS_q
 =\TS_\mu\circ(\Theta_a\bo\Theta_b)\,.
\end{equation}

The weights above preserve the support loci for the auxiliary coefficients in~\eqref{eq:aux}, so the preceding support argument applies to them as well.

Replace~$C_a,C_b$ by~$\Gg_a,\Gg_b$ from~\eqref{eq:aux} and use their exterior product on the pair. For the sum of the traces the reverse-arrow variables are independent, so their coefficient locus is the product of the two loci. The maps back to~$C_a,C_b$ induce isomorphisms on the undeformed direct images by the target comparison in Proposition~\ref{prop:exchange}, also for the pair. Consequently they induce an isomorphism on the common source of~\eqref{eq:pair}. By naturality it suffices to prove~\eqref{eq:pair} with the auxiliary coefficients. No inverse on the deformed target is needed.

For these coefficients~$f$ vanishes on the support. The graph complex is~$i_*r_*\Gg$ with trivial scaling on~$r_*\Gg$, since the reverse-arrow bundle contracts equivariantly to its zero section and the dualizing complex is a shifted pullback. By proper exchange on the support and~$\Phi_0=\mathrm{id}$, the undeformed maps~$\lambda_0$ and~$\TS_0$ become identities under the product identifications. Lemma~\ref{lem:conic} likewise gives the identity. Thus~$\Theta$ reduces to
\begin{equation*}
 \Phi_q r_*\Gg\longrightarrow r_*\Phi_{q\circ r}\Gg\,.
\end{equation*}
On the pair this is the same exchange for~$r_a\times r_b$. Thus~\eqref{eq:pair} reduces to compatibility of ordinary exchange with Thom--Sebastiani.

In the support description~$\Phi_g=i_g^*R\Gamma_{D_g}$ from Section~\ref{sec:comparison}, Thom--Sebastiani takes the exterior product with supports, enlarges supports by
\begin{equation*}
 D_g\times D_{g'}\subset D_{g\boxplus g'}\,,
\end{equation*}
and restricts to the joint zero fibres~\cite[\S1, Lemma~1.2 and Propositions~1.3--1.4]{TS}, \cite[proof of Proposition~3.11]{DM}. For a map~$l$, exchange~\eqref{eq:exchange} first uses~$R\Gamma_{D_g}l_*=l_*R\Gamma_{l^{-1}D_g}$ by localization and open restriction, then the base-change map for~$i_g^*$. The first identification respects enlargement of supports by naturality of localization and respects product supports by K\"unneth. For the second, restriction to the joint zero fibres factors through restriction to the zero fibre of the sum by pasting. Upstairs the cycles are already supported on the joint zero fibres. The base-change map for the product square is the exterior product of the two base-change maps by adjunction. This proves~\eqref{eq:pair} without assuming properness of~$r$. The construction respects the graded swap. For three factors either parenthesization enlarges the product of the three supports to the half-space for the sum and then restricts to the same joint zero locus. Thus the identifications also respect iterated multiplication. Combining~\eqref{eq:pair} with the correspondence calculation proves~\eqref{eq:product}.
\end{proof}

\section{Detecting classes by the mean loop trace}\label{sec:detect}

We will need a test for products involving a resonant BPS class. If two nonempty spectra have different means, their sum lies outside the scalar line. A class supported on that line restricts to zero there. To use this test we must show that we lose no resonant BPS classes by prescribing a nonzero mean.

For~$d\ne0$ put~$|d|=\sum_{i\in I}d_i$ and define the mean
\begin{equation*}
 z=z_d\colon S_d\longrightarrow\A^1\,,\qquad
 z(s)=\frac{1}{|d|}\sum_i\sum_{\lambda\in s_i}\lambda\,.
\end{equation*}
Use~$z$ also for its pullbacks. On representations this is the total loop trace divided by~$|d|$. Write~$0\in S_d$ for the spectrum consisting entirely of zeros.

\begin{proposition}\label{prop:detect}
If~$\mu(d)\ne0$, the complex~$\Pp_{\mu,d}$ is supported at the zero spectrum. If~$\mu(d)=0$, then for each~$b\in\C^*$ the restriction
\begin{equation}\label{eq:detect}
 \g_{\mu,d}\longrightarrow
 \coh\bigl(z_d^{-1}(b),\Pp_{\mu,d}|_{z_d^{-1}(b)}\bigr)
\end{equation}
is injective in every degree.
\end{proposition}

\paragraph{Changing stability.}
We prove the proposition by passing to semistable representations. Choose an integral linear form~$\theta\colon\mathbb Z^I\to\mathbb Z$ with~$\theta(d)=0$ such that every nonzero~$v\le d$ with~$\theta(v)=0$ is proportional to~$d$. Here~$v\le d$ means componentwise inequality. Each nonproportional~$v$ cuts out a proper hyperplane in the rational space of forms annihilating~$d$. We avoid this finite union and clear denominators. Semistability requires~$\theta(v)\le0$ for subrepresentations, with strict inequality for nonzero proper ones in the stable case. Write
\begin{equation*}
 p\colon Y\longrightarrow \coarse_d
\end{equation*}
for the projective morphism from the moduli space of semistable representations of~$\tQ$ before imposing relations. Its points are represented by polystable objects, direct sums of weight-zero stable ones~\cite[\S\S3.4--3.5]{Rei}. Let~$F$ denote the trace of~$\tW^\mu$ on~$Y$.

The stability comparison of Toda in the form of~\cite[Proposition~4.4 and (21)]{LP} applies since~$\tQ$ is symmetric. It gives
\begin{equation}\label{eq:stability}
 P_{\mu,d}\cong p_*B\,,\qquad B=\Phi_F\IC_Y[-1]
\end{equation}
when the stable locus is nonempty. Here~$\IC_Y$ is the perverse intersection complex of~$Y$ with constant coefficients on its smooth locus. Otherwise the comparison gives~$P_{\mu,d}=0$ and the proposition follows.

At this stability~$B$ is the first perverse step of the direct image from the semistable stack~\cite[(18)--(21), Theorem~2.6]{LP}. That stack is smooth, so its vanishing cycles are supported on the critical locus of the trace. This locus is closed and invariant in the semistable open. Its image under the good quotient is closed and the unique closed orbit in each fibre over that image belongs to the critical locus. Consequently every point of the support of~$B$ represents a polystable module satisfying the Jacobi relations, the equations obtained by differentiating the potential.

Let~$E$ denote the space of matrices for the doubled quiver in dimension~$d$, and put~$G=G_d$ and~$\frb=\operatorname{Lie}G$. For~$y\in E$ define the moment map by~$\mom(y)=\sum_{a\in Q_1}[y_a,y_{a^*}]$, regarding the arrow maps as blocks of endomorphisms of the total vertex space. Differentiation in the doubled arrows says that they intertwine the new loops. Differentiation in the latter gives~$\mom(y)_i=-\mu_i\omega_i$. The sum of the new loops thus defines an endomorphism on each stable factor. By Schur's lemma this endomorphism is a scalar~$\lambda$. In dimension~$v$ the total trace of the moment map is zero, so~$\lambda\mu(v)=0$. If~$\mu(d)\ne0$, proportionality forces every~$\lambda$ to be zero, proving the first assertion of Proposition~\ref{prop:detect}. For the rest of this section suppose~$\mu(d)=0$. Then every stable factor has~$\mu(v)=0$. To prove injectivity we first separate the mean coordinate from the trace function near the fibre of~$p$ over zero.

\begin{lemma}\label{lem:slice}
Let~$C=p^{-1}(0)$ be the fibre over the class of the zero matrices. Then~$(\Phi_z B)|_C=0$.
\end{lemma}
\begin{proof}
Take a point of~$C\cap\operatorname{supp}B$. Its spectrum is zero, so the scalars on all the stable factors vanish. We can write its representative as~$(x,0)$ with~$x\in E$ and~$\mom(x)=0$. Removing zero loops changes no subrepresentations, so~$x$ remains polystable. Write~$x=\bigoplus_j S_j\otimes\C^{m_j}$ with the~$S_j$ pairwise nonisomorphic stable representations. Its stabilizer is~$H=G_x=\prod_j\GL_{m_j}$ with Lie algebra~$\frh$. On~$\frb$ use the trace pairing~$\langle A,B'\rangle=\sum_i\Tr(A_i B'_i)$ and the second form
\begin{equation*}
 D_\mu(u,v)=\sum_i\mu_i\Tr(u_i v_i)\,.
\end{equation*}
On the~$j$th block of~$\frh$ these restrict to matrix trace pairing multiplied by~$|\dim S_j|$ and~$\mu(\dim S_j)$ respectively, where~$\dim S_j$ denotes its dimension vector. The first multiplier is positive and the second is zero. Thus~$\frb=\frh\oplus\frm$ with~$\frm=\frh^\perp$ for ordinary trace, and~$D_\mu$ vanishes on~$\frh\times\frh$.

Equip~$E$ with the symplectic form
\begin{equation*}
 \Omega(u,v)=\sum_{a\in Q_1}\Tr(u_a v_{a^*}-v_a u_{a^*})\,.
\end{equation*}
Identify~$\frb$ with its dual by the trace pairing. If~$A\in\frb$ and~$y,v\in E$, cyclicity of trace gives
\begin{equation*}
 \langle\mom(y),A\rangle=\tfrac12\Omega(A\cdot y,y)\,,\qquad
 \langle\ds\mom_x(v),A\rangle=\Omega(A\cdot x,v)\,,
\end{equation*}
where~$A\cdot y$ is the infinitesimal action. Equivariance and~$\mom(x)=0$ show that~$\ds\mom_x$ vanishes on the orbit tangent space~$O=\frb\cdot x$, so~$O$ is isotropic.

We construct an~$H$-invariant isotropic dual~$T$ to~$O$. Reductivity gives a splitting~$j\colon O^*\to E$ with~$\Omega(u,j\lambda)=\lambda(u)$ for~$u\in O$. Define~$A_0\colon O^*\to O$ by~$\nu(A_0\lambda)=-\Omega(j\lambda,j\nu)/2$. For~$\lambda,\nu\in O^*$ we then have
\begin{equation*}
 \Omega((j+A_0)\lambda,(j+A_0)\nu)
 =\Omega(j\lambda,j\nu)+\nu(A_0\lambda)-\lambda(A_0\nu)=0\,.
\end{equation*}
Take~$T=(j+A_0)(O^*)$ and~$N=(O\oplus T)^\perp$ with respect to~$\Omega$. Thus~$E=O\oplus T\oplus N$.

Use the transverse slice with doubled part~$x+l+n$ for~$l\in T$, $n\in N$, and arbitrary loop matrices~$\omega=\eta+W$ for~$\eta\in\frh$, $W\in\frm$. Write~$\mom_{\frh}$ and~$\mom_{\frm}$ for the restrictions of the moment covector to~$\frh$ and~$\frm$, respectively. We have the exact identity
\begin{equation*}
 \mom_{\frh}(x+l+n)=\mom_{\frh}(n)\,.
\end{equation*}
Indeed~$\frh$ fixes~$x$, preserves~$T,N$, and~$T$ is isotropic and orthogonal to~$N$. The derivative of~$\mom_{\frm}$ in~$l$ at the origin identifies~$T$ with~$\frm^*$ by the perfect pairing with~$O$. Replace~$l$ by the coordinate
\begin{equation*}
 Y'=\mom_{\frm}(x+l+n)+D_\mu(\eta+W/2,-)|_{\frm}\,.
\end{equation*}
Keeping~$n,\eta,W$ fixed, this is an~$H$-equivariant polynomial change of coordinates that is \'etale at the origin. To compute the trace, expand it as
\begin{equation*}
 F=\langle\mom(x+l+n),\eta+W\rangle+\tfrac12 D_\mu(\eta+W,\eta+W)\,.
\end{equation*}
The term~$D_\mu(\eta,\eta)$ vanishes, and the new coordinate~$Y'$ absorbs both remaining quadratic terms. Hence
\begin{equation}\label{eq:slice}
 F=\langle Y',W\rangle+\langle \mom_{\frh}(n),\eta\rangle\,.
\end{equation}
Let~$\mathbf1$ be the simultaneous identity at all vertices and write~$\eta=z\mathbf1+\eta_0$ with~$\eta_0$ of total trace zero. This gives precisely the mean~$z$, since~$\mathbf1\in\frh$ and~$W\in\frm$. Since~$\langle\mom_{\frh}(n),\mathbf1\rangle=0$,~\eqref{eq:slice} is independent of~$z$.

We now descend these coordinates to the coarse space. Choose a semi-invariant nonzero at~$(x,0)$ defining a principal affine semistable chart~$U$. Its quotient by~$G$ is an open neighbourhood of our point in~$Y$. The character of this semi-invariant restricts trivially to~$H$ because~$H$ fixes~$(x,0)$. The intersection~$S'$ of the slice with~$U$ is affine and~$H$-invariant.

The map of quotient stacks~$[S'/H]\to[U/G]$ is representable since~$H\hookrightarrow G$. It is \'etale at our point since the differential of~$G\times^H S'\to U$ identifies the orbit directions with~$O$ and the slice directions with~$T\oplus N\oplus\frb$. The orbits are closed in their respective fibres and the stabilizers agree. Luna's fundamental lemma~\cite[Theorem~3.14]{AHR} therefore gives an \'etale map on the good moduli spaces. The same argument applies to the coordinate change between the two~$H$-spaces at their fixed origins. Thus the analytic germs agree. As~$H$ fixes the~$z$-coordinate and acts independently of it on the others, the quotient germ is a product with the~$z$-line. The intersection complex on this product is the exterior product with~$\Q_{\A^1}[1]$. Smooth pullback for cycles in~\eqref{eq:slice} makes~$B$ locally constant in this direction. Its cycles for~$z$ vanish.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:detect}]
For a scalar~$b\ne0$ put~$Y_b=z^{-1}(b)\subset Y$. Scale the doubled arrows with weight one and the new loops with weight two. Nonzero scalars preserve semistability and give~$F$ and~$z$ weights four and two. On the affine quotient~$\coarse_d$ the action extends to a contraction to zero.

We first describe the behaviour of~$B$ under scaling. On~$Y\times\C$ the automorphism~$(y,s)\mapsto(e^{s/2}\cdot y,s)$ preserves the intersection complex and replaces~$F$ by~$e^{2s}F$. In the exponential cover defining nearby cycles, translation of the logarithm by~$2s$ identifies the two covers compatibly with specialization. It therefore identifies the vanishing cycles as well. By smooth pullback, the pullback of~$B$ along~$(y,s)\mapsto e^{s/2}\cdot y$ is the pullback along projection to~$Y$, with the identity at~$s=0$. In particular~$B$ is constant along positive real scaling.

We next show that restriction to~$C$ induces an isomorphism on ordinary cohomology of~$B$. Choose homogeneous coordinates~$x_i$ of positive weights~$w_i$ embedding~$\coarse_d$ in affine space, and a common multiple~$m$ of these weights. The radius
\begin{equation*}
 \rho=\left(\sum_i |x_i|^{2m/w_i}\right)^{1/(2m)}
\end{equation*}
is proper and has weight one for positive real scaling. The map~$\rho p$ is proper and~$(\rho p)_*B$ is constant on the open ray by radial trivialization. The extension by zero of a constant complex on the open ray has zero ordinary cohomology on the closed ray, by localization for its constant extension. Localization for~$(\rho p)_*B$ and proper base change at zero give the claimed restriction isomorphism.

Let~$a\colon\widehat Y^\times\to Y$ be the pullback of the exponential cover~$s\mapsto be^s$ over~$z\ne0$, followed by the open inclusion. For~$i\colon Y_0=z^{-1}(0)\hookrightarrow Y$, the unshifted nearby cycles are~$\psi_z B=i^*a_*a^*B$. Since~$C\subset Y_0$, we may restrict the adjunction unit to~$C$. This gives the composite
\begin{equation}\label{eq:nearby}
 \coh(Y,B)\longrightarrow\coh(\widehat Y^\times,a^*B)
 \longrightarrow\coh(C,(\psi_z B)|_C)
\end{equation}
whose second arrow restricts~$a_*a^*B$ to~$C$. The composite is restriction to~$C$ followed by specialization~$B|_C\to(\psi_zB)|_C$. The cone of specialization is~$(\Phi_zB)[1]|_C$, which is zero by Lemma~\ref{lem:slice}. The composite is therefore an isomorphism and the first arrow is injective.

The map~$(y,s)\mapsto(e^{s/2}\cdot y,s)$ identifies~$Y_b\times\C$ with~$\widehat Y^\times$. By the scaling calculation,~$a^*B$ corresponds to the pullback of~$B|_{Y_b}$. Evaluation at~$s=0$ is an isomorphism on sections since~$\C$ is contractible. Its composite with the first arrow in~\eqref{eq:nearby} is restriction to~$Y_b$, hence injective.

Finally set~$h_b=(\bar r_d p)|_{Y_b}\colon Y_b\to z_d^{-1}(b)$. By~\eqref{eq:stability},~$\Pp_{\mu,d}\cong(\bar r_d p)_*B$. The ordinary base-change morphism
\begin{equation*}
 \Pp_{\mu,d}|_{z_d^{-1}(b)}\longrightarrow h_{b*}(B|_{Y_b})
\end{equation*}
makes restriction to~$Y_b$ factor through~\eqref{eq:detect}. The composite is injective, so~\eqref{eq:detect} is injective. This argument requires no properness of~$\bar r_d$.
\end{proof}

\section{Transporting the undeformed generators}\label{sec:transport}

There are two ways to produce generators of~$\BbbH_\mu$. One starts with its own first perverse step. The other starts with the first step at parameter zero and applies the comparison~\eqref{eq:theta}. We compute the bracket for the second system here. Section~\ref{sec:identify} explains why this calculation determines the intrinsic BPS bracket.

\paragraph{Ordered PBW maps.}
Recall the determinant action~$u$ from Section~\ref{sec:intro}. For either parameter~$\nu=0,\mu$, the relative PBW map uses the copies
\begin{equation*}
 P_{\nu,d}[-2j]\xrightarrow{\ u^j\ }\HH_{\nu,d}\,,\qquad j\ge0\,,
\end{equation*}
where the split inclusion precedes the cup product. The theorem of Davison and Meinhardt~\cite[Theorem~C, Corollary~6.10]{DM}, in the conventions of~\cite[(22)--(24), Theorem~2.6]{LP}, identifies the symmetric algebra on these copies with the relative Hall complex by symmetrized multiplication. Here the tensor product of two complexes on~$\coarse_a,\coarse_b$ is their external product pushed along the finite direct-sum map~$\coarse_a\times \coarse_b\to \coarse_{a+b}$. The quiver is symmetric, the sign is as in Section~\ref{sec:lines}, and we take all representations with no auxiliary equivariance.

Fix a total order on the blocks~$(d,j)$. Multiply in this order, retaining graded symmetrization within each block. This still gives an isomorphism of complexes. Indeed exterior products and finite direct image along direct sum are perverse exact in the relevant degrees. The map on perverse cohomology is unchanged since the induced product there is supercommutative by~\cite[Theorem~2.6]{LP}. We call such an ordered product a \emph{PBW word}. A block used several times contributes the average over its permutations with Koszul signs. The length counts all factors with multiplicity. In dimension~$d$ the length is at most~$|d|$. Moreover, each fixed perverse degree receives contributions from only finitely many shifts, since the block~$(d,j)$ has perverse degree~$1+2j$.

Push the ordered map to the spectra. The direct-sum maps then become the finite additions in Section~\ref{sec:products}, by composition and K\"unneth. For~$\nu=\mu$ take ordinary sections to obtain a PBW decomposition of~$\BbbH_\mu$ in the blocks~$u^j\g_{\mu,d}$. For~$\nu=0$ first apply~$\Phi_{q_d}$ in each total dimension~$d$, then take sections and apply~$\Theta_d$. By~\eqref{eq:ts}, Proposition~\ref{prop:product} and the isomorphism on sections in~\eqref{eq:theta}, this gives a second ordered PBW decomposition of the same algebra. The Thom--Sebastiani maps respect the symmetrizers. On the individual factors the required support condition follows directly from~\eqref{eq:constant} and the scalar quadratic. Thus a transported block of index~$j$ is obtained by applying~$u^j$ \emph{before} taking the quadratic cycles. We do not assume that~$\Theta$ commutes with cup product by~$u$.

Write~$\LL_d$ for the transported block with~$j=0$, namely the image on sections of
\begin{equation}\label{eq:L}
 \Phi_{q_d}\Pp_{0,d}\xrightarrow{\ \Phi_{q_d}\iota_{0,d}\ }
 \Phi_{q_d}A_{0,d}\xrightarrow{\ \Theta_d\ } A_{\mu,d}\,.
\end{equation}
The first arrow is split and the second is an isomorphism on sections. On the scalar line~$q_d$ is~$\mu(d)z^2/2$, so~$\LL_d$ is a copy of~$\g_{0,d}[-\epsilon_d]$. Indeed the shifted cycles of a nonzero quadratic on the line give one copy of~$\Q[-1]$ at zero. The blocks of index~$j$ in both decompositions have the degrees of~\eqref{eq:degree} increased by~$2j$.

\begin{proposition}\label{prop:model}
The subspace~$\LL=\bigoplus_{d\ne0}\LL_d$ is a Lie subalgebra of~$\BbbH_\mu$ isomorphic to~$R\ltimes V[-1]$, preserving both gradings.
\end{proposition}
\begin{proof}
At either parameter the relative commutator on two first steps factors through the first step, as in~\cite[\S5.2, (59)--(60)]{LP}. Indeed the source on the coarse space is in perverse degree two, so the map factors through truncation at two. Its projection to degree two is zero by supercommutativity on perverse cohomology. A morphism between two objects concentrated in perverse degree two is determined by its perverse cohomology in that degree. The split truncation then gives the claimed factorization. This proves closure on sections for~$\g_\mu$. For~$\LL$, use the factorization at zero, push to spectra and take quadratic cycles. The symmetry of~\eqref{eq:ts} and Proposition~\ref{prop:product} prove closure and identify the bracket with the resulting map on sections.

For~$d=a+b$ with both inputs nonzero the pushed undeformed bracket has the form
\begin{equation}\label{eq:matrix}
 e_*\Q_{\A^2}\otimes\g_{0,a}\otimes\g_{0,b}
 \longrightarrow\delta_{d*}\Q_{\A^1}\otimes\g_{0,d}\,,\qquad
 e(x,y)=\delta_a(x)+\delta_b(y)\,.
\end{equation}
The map~$e$ is finite. The inverse image of the scalar line is the diagonal on underlying analytic spaces, since both input divisors are nonempty. The inverse image maps homeomorphically onto the scalar line. Proper base change therefore gives~$\delta_d^*e_*\Q_{\A^2}=\Q_{\A^1}$ even for proportional dimension vectors. No scheme-theoretic multiplicity enters this pullback. By adjunction a map from a coefficient of degree~$k$ on the left to one of degree~$l$ on the right is therefore specified by
\begin{equation*}
 \Hom(\Q_{\A^1}[-k],\Q_{\A^1}[-l])=H^{k-l}(\A^1,\Q)\,.
\end{equation*}
Only~$k=l$ contributes. In that degree the generator is diagonal restriction and induces the identity on ordinary sections of the constant factors. Thus~\eqref{eq:matrix} is precisely restriction times the undeformed bracket.

The scalar quadratic on the plane is
\begin{equation}\label{eq:plane}
 q_d e(x,y)=\tfrac12\mu(a)x^2+\tfrac12\mu(b)y^2\,.
\end{equation}
Choose once for each~$c\in\C^*$ a generator of the reduced degree-zero cohomology of the two-point Milnor fibre of~$cz^2/2$. Use it in all dimensions with evaluation~$c$. If both inputs are resonant, cycles on the plane and diagonal are the identity. If only~$a$ is resonant, the function is pulled back from~$y$, and restriction to the diagonal preserves~$y$. In a small polydisc the Milnor fibre consists of two discs, and the diagonal picks one point in each. Restriction identifies the reduced cohomology with the same chosen generator. On the plane the resulting shifted constant sheaf is supported on~$y=0$, a contractible line, so this computes the map on sections. The Thom--Sebastiani map with a zero-function factor is this smooth pullback identification. Indeed the support inclusion in Section~\ref{sec:products} is an equality for a zero-function factor. The same argument works with the inputs exchanged, since the original coefficients are even.

If neither input is resonant, each surviving coefficient map before cycles has equal original degrees on the two sides. After cycles the input degree has increased by two and the output degree by at most one. Its map on sections vanishes. This gives exactly the bracket in Theorem~\ref{thm:main}.
\end{proof}

\section{Identifying the intrinsic BPS Lie algebra}\label{sec:identify}

We compare~$\LL$ with~$\g_\mu$ in~$\BbbH_\mu$. In general the coefficients of the Kac polynomials can occur in many degrees. A single BPS class can have the same degree as a product or a positive power of~$u$ times a different BPS class. The spectral support test below will rule out products with a resonant factor. We will discard the other products modulo~$J^2$ and then distinguish the first step from its higher descendants by a derivation.

\paragraph{The lowering operator.}
Write~$\DB G$ for the classifying stack of a group~$G$. Tensoring the vertex bundles by a common line gives
\begin{equation*}
 b\colon\DB\C^*\times\X_d\longrightarrow\X_d\,,\qquad (L,E)\longmapsto L\otimes E\,.
\end{equation*}
The map preserves semisimplification, spectra and both traces. It is the projection after the automorphism~$(L,E)\mapsto(L,L\otimes E)$, so smooth pullback applies to critical complexes with coefficients~$b^*C_d$. Let~$v$ denote the first Chern class of the universal line. Using~$H^*(\DB\C^*,\Q)=\Q[v]$, define~$\partial$ to be the coefficient of~$v$ in the resulting pullback~$b^*\colon\BbbH_{\mu,d}\to\Q[v]\otimes\BbbH_{\mu,d}$.

\begin{lemma}\label{lem:lower}
The tensor-by-line lowering operator~$\partial$ on~$\BbbH_\mu$ is a derivation of degree~$-2$ preserving dimension vectors. It annihilates both~$\g_\mu$ and~$\LL$. For~$x\in\g_{\mu,d}$ one has~$\partial(u^j x)=j|d|u^{j-1}x$ for all~$j\ge1$.
\end{lemma}
\begin{proof}
Tensoring an exact sequence tensors both ends by the same line. Hence~$b^*$ respects Hall products, and taking the linear coefficient gives the derivation property~\cite[\S4.2, (46), Proposition~4.2 and proof of Proposition~4.3]{Heis}. Since~$b^*u=u+|d|v$, it suffices to show that~$\partial$ kills both copies of the index-zero classes.

The coaction already exists on~$\HH_{\nu,d}$ for~$\nu=0,\mu$ by the pullback unit over~$\coarse_d$. Its coefficient of~$v$ maps to~$\HH_{\nu,d}[-2]$. This target starts in perverse degree three, so the coefficient kills~$P_{\nu,d}$ as a morphism. This proves the assertion for~$\g_\mu$, as in the proof of~\cite[Proposition~4.5]{Heis}.

To treat~$\LL$, we must also check that the coaction commutes with~\eqref{eq:theta}. The same pullback unit defines the coaction on the graph complex~$K_d$, equivariantly for reverse-arrow scaling. The exchange square for~$\lambda_q$ commutes by composition of exchange for the graph map with that for~$b$, followed by smooth pullback, exactly as for the unit in Proposition~\ref{prop:product}. For the extra factor~$\DB\C^*$ the graph direct image is~$\Q[v]\otimes K_d$ by K\"unneth, with the same identity on the critical side. Under these identifications exchange is coefficientwise. Indeed the projection off the extra factor is a product, and on each summand its unit followed by cup product with~$v^j$ commutes with exchange by naturality and smooth pullback. Lemma~\ref{lem:conic} is natural for the equivariant unit and commutes with these direct sums of shifts, taken in fixed degree ranges. This proves compatibility for~$\lambda_0$, its inverse and the remaining maps in~\eqref{eq:theta}. The vanishing of the coefficient on~$P_{0,d}$ therefore persists through~\eqref{eq:L}, proving~$\partial\LL=0$.
\end{proof}

\paragraph{Detecting products.}
Call a block resonant if its dimension vector is resonant. The next test uses the freedom to prescribe different nonzero means on different resonant blocks.

\begin{lemma}\label{lem:test}
For~$d\ne0$, let a class in~$\BbbH_{\mu,d}$ restrict to zero outside the scalar line in~$S_d$. In its intrinsic PBW expansion, every word of length at least two containing a resonant factor has zero coefficient. If the class restricts to zero outside the origin, the same holds for a single resonant factor.
\end{lemma}
\begin{proof}
The projections for this expansion come from the inverse PBW isomorphism of complexes pushed to~$S_d$. Thus the same restriction vanishing holds after every projection.

Fix a multiset of blocks~$(d^{(i)},j_i)$ of length~$k\ge2$ and total dimension~$d$. Split its graded symmetric factors into the full tensor product by averaging. This is injective on sections. The projected class then lies in the hypercohomology of
\begin{equation*}
 \sigma_*\left(\mathop{\bo}_{i=1}^{k}\Pp_{\mu,d^{(i)}}[-2j_i]\right),
 \qquad \sigma\colon\prod_{i=1}^k S_{d^{(i)}}\longrightarrow S_d
\end{equation*}
for finite spectral addition. Hence on the product the resulting section restricts to zero wherever the sum is outside the scalar line, by open restriction of direct image.

Suppose some~$d^{(i)}$ is resonant. For all resonant factors choose pairwise distinct nonzero means and restrict to the respective mean fibres. For every other factor restrict to the zero spectrum. The latter restriction is an isomorphism because the complex is supported at that point by Proposition~\ref{prop:detect}. The sum cannot be scalar, since then every entry of every nonempty factor would be the same scalar and all means would agree. On the other hand this restriction is injective on the whole tensor product of cohomologies by Proposition~\ref{prop:detect} and K\"unneth. The projected component is therefore zero. This argument works simultaneously for all degrees in each block.

For the last assertion restrict the projected singleton to any nonzero mean fibre and apply Proposition~\ref{prop:detect} once more.
\end{proof}

\paragraph{The powers of the odd ideal.}
Recall that~$J$ is generated by all odd elements. Equivalently, it is generated by the full components~$\BbbH_{\mu,d}$ with~$\mu(d)\ne0$. Indeed, by~\eqref{eq:degree}, an intrinsic PBW letter is odd exactly when its dimension is nonresonant. Every odd word contains such a letter, and by additivity of~$\mu$ so does every word of nonresonant total dimension. Since PBW words span, both ideals are generated by the nonresonant letters.

\begin{proposition}\label{prop:filtration}
Let~$J$ be the ideal generated by the odd elements of~$\BbbH_\mu$. For every~$k\ge0$, in either PBW decomposition, $J^k$ is the span of the words with at least~$k$ nonresonant factors, counted with multiplicity. Moreover~$\partial J^k\subseteq J^k$.
\end{proposition}
\begin{proof}
First use the intrinsic decomposition and let~$F^k$ denote the indicated span. To prove multiplicativity we need a bound on commutators when interchanging two factors. Give a generator~$u^j x$, $x\in\g_{\mu,d}$, the perverse degree~$1+2j$ and add these degrees on words. This use of the perverse filtration is on the coarse spaces, before projection to spectra.

If two generators have total perverse degree~$w$, their commutator is a sum of intrinsic words of perverse degree strictly less than~$w$. Indeed the two-factor source on the coarse space is a shifted perverse object in degree~$w$. The inverse ordered PBW isomorphism projects onto summands which are shifted perverse objects of the indicated degrees. Projections to degrees greater than~$w$ vanish by truncation orthogonality. For degree~$w$ the map is determined by its perverse cohomology in that degree and vanishes by the supercommutativity in~\cite[Theorem~2.6]{LP}. Taking sections gives the asserted strict decrease.

We claim that each word replacing this pair in its commutator has at least as many nonresonant factors as the pair did. The assertion is vacuous for two resonant inputs. For one nonresonant input, the sum of the two dimension vectors is nonresonant, forcing at least one such factor in every word. For two nonresonant inputs, both classes come from complexes supported at the zero spectrum by Proposition~\ref{prop:detect}, including after cup products. Spectral addition therefore makes the commutator vanish off zero. Lemma~\ref{lem:test} excludes every word with a resonant factor. The remaining individual generators are odd by~\eqref{eq:degree}, while the commutator of the two odd inputs is even. Hence the remaining words have length at least two.

Now straighten any product by induction on its total perverse degree. Modulo terms of smaller degree with at least the original count, adjacent swaps are allowed with the graded sign by the preceding paragraph. Put the blocks in order and average over all permutations within each block. Each error term has smaller degree and can be straightened by induction. This includes the case of repeated odd factors whose graded symmetrization vanishes. Thus~$F^iF^j\subseteq F^{i+j}$, with~$F^0=\BbbH_\mu$.

Every component of nonresonant dimension lies in~$F^1$, so~$J^k\subseteq F^k$. Conversely each ordinary product in the defining averages for~$F^k$ has at least~$k$ factors in~$J$, proving equality. Each nonresonant transported letter also belongs to~$J$, by its dimension. Thus the indicated transported words lie in~$J^k$. For each multiset of blocks, the two spaces of PBW words have equal graded dimensions by~\eqref{eq:degree} and the description following~\eqref{eq:L}. In a fixed dimension vector there are only finitely many possible factor dimensions. Their BPS degrees are bounded below, so at fixed total cohomological degree the sums of the exponents~$j$ are bounded as well. Comparing dimensions in each bidegree now proves equality for the transported words. Finally~$\partial$ is a derivation preserving dimension vectors, so it preserves the generating components of~$J$ and hence all its powers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:filtration}, in the quotient algebra~$\BbbH_\mu/J^2$ all single generators in either PBW system remain linearly independent within that system. Let~$l\in\LL_d$. The source of~\eqref{eq:L} is supported on the scalar line by~\eqref{eq:constant}, so~$l$ vanishes off that line. Lemma~\ref{lem:test} therefore eliminates all intrinsic words of length at least two having a resonant factor. Every other word of length at least two belongs to~$J^2$. We obtain
\begin{equation*}
 l\equiv\sum_{j\ge0}u^j x_j\pmod{J^2}\,,\qquad x_j\in\g_{\mu,d}\,.
\end{equation*}
Apply~$\partial$ and use Lemma~\ref{lem:lower}. The left side vanishes and the right side becomes~$\sum_{j\ge1} j|d|u^{j-1}x_j$. Independence of the single generators in the quotient forces~$x_j=0$ for every~$j>0$.

Thus the image of~$\LL$ in~$\BbbH_\mu/J^2$ lies in the image of~$\g_\mu$. The two images have equal dimension in every bidegree by~\eqref{eq:degree}, and both Lie algebras inject. Their common image identifies the two as graded Lie algebras. Proposition~\ref{prop:model} gives~\eqref{eq:main}.
\end{proof}

\section{Real root strings and bracket images}\label{sec:finish}

Theorem~\ref{thm:main} reduces brackets with a real root vector to an ordinary root string whenever one input is resonant. We first compute the entire string in the undeformed algebra. We then apply the calculation to Kronecker quivers and to the real and imaginary roots of ADE diagrams.

\begin{proof}[Proof of Theorem~\ref{thm:strings}]
We use the generalized Kac--Moody description of Davison, Hennecart and Schlegel Mejia~\cite[Theorem~1.2, \S\S3.1--3.2, \S7.9 and Proposition~8.4]{DHS}. Their sign in~\S8.2 is~$\chi_Q$. For this proof we use their positive-half convention. For the ADE calculation below we use the negative root convention of Section~\ref{sec:lines}. The change of sign on the ordinary Kac--Moody summand takes place in degree zero. The affine central vectors~$c_n$ of~\eqref{eq:aff} retain degree~$-2$.

The full graded Lie algebra contains~$\g_0$ as its strictly positive half and is integrable for the Kac--Moody subalgebra on the loopless vertices, as in the proof of~\cite[Proposition~7.18]{DHS}. In the dimension grading, the simple triple~$(E_i,F_i,H_i)$ for such a vertex has cohomological degree zero, and~$H_i$ acts on grade~$d$ by~$(e_i,d)_Q$~\cite[\S8.2 and the discussion following (9.5)]{DHS}. The automorphism
\begin{equation*}
 \exp(\operatorname{ad} E_i)\exp(-\operatorname{ad} F_i)\exp(\operatorname{ad} E_i)
\end{equation*}
is defined by local nilpotence and preserves cohomological degree. It fixes each coset of~$\mathbb Z e_i$ setwise and negates the~$H_i$-weight. Since the weights on that coset increase by two at each step, it takes grade~$d$ to grade~$d-(e_i,d)_Q e_i$.

Conjugating the simple triples by these automorphisms gives a root~$\mathfrak{sl}_2$ for~$\alpha$. Its coroot acts on grade~$d$ by~$(\alpha,d)_Q$, since the reflections preserve the form. The root line is one-dimensional, so rescaling the raising and lowering operators by inverse scalars realizes any nonzero vector of~$\g_{0,\alpha}$ as the raising operator.

In a fixed cohomological degree, take the sum of the full algebra components with dimensions~$\beta+\mathbb Z\alpha$. This is a locally finite~$\mathfrak{sl}_2$-module under the adjoint action. Its weights~$m+2j$ distinguish the dimensions~$\beta+j\alpha$. We need the full Lie algebra to apply lowering operators. Both endpoints~$\beta$ and~$\beta+k\alpha$ are nonzero and nonnegative, so their components already belong to the positive half. On any irreducible finite-dimensional summand of highest weight~$h$, the weights run from~$-h$ to~$h$ by twos and all successive raising maps between them are nonzero. If~$m\le-k$ and weight~$m$ occurs, then~$m+2k\le-m\le h$, so the~$k$th power of the raising operator is injective there. If~$m\ge-k$ and weight~$m+2k$ occurs, then~$m\ge-(m+2k)\ge-h$, proving surjectivity. One can apply these tests in a finite-dimensional submodule containing any specified source or target vector.

If~$\mu(\alpha)=0$, Theorem~\ref{thm:main} transfers the entire string computation to~\eqref{eq:powers}, since the evaluations along the string are constant. If~$\mu(\alpha)\ne0$ and~$\mu(\beta)=0$, the first bracket is still the undeformed map up to the degree shift of the target. All further brackets with~$X$ vanish because the first image is in the abelian ideal. With both evaluations nonzero the first bracket already vanishes. For~$k=1$ the injectivity or surjectivity test works in the same direction in all degrees. Taking dimensions and using~\eqref{eq:degree} proves~\eqref{eq:max}.
\end{proof}

\paragraph{An example of arbitrary arrow multiplicity.}
Let~$Q$ have~$s\ge1$ arrows from vertex one to vertex two. Put~$\mu=(0,1)$, $\alpha=e_1$ and~$\beta=(j,1)$ with~$0\le j\le s$. Over a finite field the arrow matrices combine to a map from a~$j$-space to the coordinate~$s$-space. A nontrivial kernel splits off a summand supported at vertex one. Conversely an injection has only scalar endomorphisms, even after extension of the field, so it is absolutely indecomposable. Its isomorphism class is determined by its image, since change of basis at vertex two acts by a common scalar. Thus~$a_{Q,(j,1)}(q)$ counts~$j$-planes in the~$s$-space. Row echelon form partitions the planes into affine cells, one per choice of pivot columns, giving~$a_{Q,(j,1)}(1)=\binom{s}{j}$.

Choose~$0\ne X\in\g_{\mu,e_1}$. Here~$m=2j-s$. For~$0\le j<s$, Theorem~\ref{thm:strings} gives the rank
\begin{equation*}
 \operatorname{rank}\bigl(\operatorname{ad}X|_{\g_{\mu,(j,1)}}\bigr)
    =\min\left\{\binom{s}{j},\binom{s}{j+1}\right\}\,.
\end{equation*}
For~$2j<s$ the opposite dimensions are related by
\begin{equation*}
 (\operatorname{ad}X)^{s-2j}\colon
 \g_{\mu,(j,1)}\xrightarrow{\ \sim\ }\g_{\mu,(s-j,1)}\,.
\end{equation*}
For~$s=3$ the dimensions are~$1,3,3,1$. In particular the middle map is an isomorphism and the threefold bracket carries the first line onto the last.

\begin{proof}[Proof of Corollary~\ref{thm:ranks}]
If both evaluations are nonzero, the abelian ideal in Theorem~\ref{thm:main} gives zero. Otherwise the image has the same dimension as in~$\g_0$. In finite type two roots with root sum have inner product~$-1$ in the normalization of squared length two. The bracket is nonzero by the root~$\mathfrak{sl}_2$ calculation. A vector of root~$-\beta$ has weight~$-1$ for the raising root~$-\alpha$ and cannot be a highest weight vector in a finite-dimensional representation. The target is a line.

In affine type use~\eqref{eq:aff} and the untwisted loop realization~\cite[Chapters~6--7, Theorem~7.4]{Kac}. Write a real root as~$a+m\delta$ with~$a$ a finite root. Its negative root space is the finite root line of weight~$-a$ in mode~$-m$. The negative space for~$n\delta$ in~$\wt_Q^-$ is the finite Cartan subalgebra in mode~$-n$. There is no affine central term in a bracket of negative root spaces with nonzero root sum.

For two real inputs with real sum, the finite parts have root sum and the same finite calculation applies. With imaginary sum the finite parts are opposite, so the image is the coroot line in the indicated Cartan mode. For one imaginary and one real input the Cartan mode acts by evaluation of the finite root, a nonzero functional. The image is the entire real line in the shifted mode. Finally, two negative Cartan modes commute. In all cases the extra~$c_n$ are central. This proves~\eqref{eq:rank}, and~\eqref{eq:degree} gives the stated dimensions and equalities.
\end{proof}

\section{Commutators of Hall generators}\label{sec:selection}

We return to the full Hall algebra and allow every descendant index. At parameter zero the commutator of two elements of~$\ga_0$ again lies in~$\ga_0$ on ordinary cohomology. At the level of complexes, however, a component with two output factors can vanish on ordinary sections and survive after quadratic vanishing cycles. This is the source of the correction in~\eqref{eq:relations}.

Fix an order of the undeformed PBW blocks and choose homogeneous bases in~$\g_{0,d}$ for all~$d\ne0$. Take two homogeneous basis vectors of dimensions~$a,b\ne0$ with descendant indices~$i,j\ge0$. Let~$p$ be their total degree, including~$2i+2j$. Push their relative commutator to~$S_d$, $d=a+b$, and apply the inverse ordered PBW map. Fix an output of length~$k\ge1$, split its graded symmetric factors into the full tensor product by averaging and take a coefficient of total degree~$s$, again including all descendant shifts. By~\eqref{eq:constant} the resulting map has the form
\begin{equation}\label{eq:entry}
 f\colon e_*\Q_{\A^2}[-p]\longrightarrow w_*\Q_{\A^k}[-s]\,,
 \qquad w(z_1,\ldots,z_k)=\sum_{\ell=1}^k\delta_{d^{(\ell)}}(z_\ell)\,.
\end{equation}
Here~$e(x,y)=\delta_a(x)+\delta_b(y)$ as in~\eqref{eq:matrix}, the nonzero dimensions~$d^{(\ell)}$ sum to~$d$, and~$p,s$ are even degrees measured before taking quadratic cycles. Both~$e$ and~$w$ are finite, being composites of closed embeddings with finite spectral addition. The commutator includes the interchange of the two input factors and uses the fixed twist.

\begin{lemma}\label{lem:away}
The map~\eqref{eq:entry} vanishes on~$U=S_d\setminus\delta_d(\A^1)$ as a morphism of complexes.
\end{lemma}
\begin{proof}
\emph{Local vanishing.}
Outside the image of~$e$ the source is zero. Near the image of an ordered pair of distinct scalars, we use the spectra to recover the two determinant classes on the middle representation. Choose disjoint analytic discs about them and restrict to spectra in the union of the discs with the prescribed vertex counts in each. In the source retain the summand assigning the first end to the first disc and the second end to the second disc. The counts at the ends are locally constant, so this restriction picks out an open and closed part of the extension correspondence over this neighbourhood. If both assignments are possible we treat the two source summands separately.

On the stack of middle representations the distinguished loops split each vertex bundle into two analytic subbundles for the two discs. Indeed the spectral projector for a disc with positively oriented boundary~$\Gamma$ disjoint from the spectrum of the vertex loop~$T$ is
\begin{equation*}
 \frac{1}{2\pi\sqrt{-1}}\int_\Gamma(z\,\mathrm{id}-T)^{-1}\,\mathrm dz\,.
\end{equation*}
These projectors commute with intertwining maps of the vertex loops. On the chosen extension locus the projected exact sequences at each vertex identify the two subbundles with the respective end bundles. This works in either order of the extension and requires no splitting of the arrows.

Let~$h_1,h_2$ be the first Chern classes of the determinants of the sums over the vertices of these two subbundles. On the extension stack the product of the two end classes with exponents~$i,j$ is~$\pi_{\mathrm m}^*(h_1^i h_2^j)$ in either order, with~$\pi_{\mathrm m}$ as in Section~\ref{sec:products}. Thus each descendant product on this source summand is the corresponding product of index-zero classes followed by this same cup action before direct image to spectra. Indeed the smooth pullback unit respects cup products, and proper integration respects the action from the middle by the projection formula. These identities hold on the critical complexes since cup actions by ordinary classes commute with the support and restriction maps defining cycles. The classes are even, so the same operation applies to the two signed terms of the commutator. The index-zero commutator factors through~$\Pp_{0,d}$ by the proof of Proposition~\ref{prop:model}. It vanishes here by~\eqref{eq:constant}, so the descendant commutator vanishes locally as well.

\emph{Global vanishing.}
A morphism in the derived category need not be detected by restriction to small open sets. To see why these restrictions suffice here, let~$\Delta_k$ denote the small diagonal in~$\A^k$ and put~$B=\A^2\setminus\Delta_2$. The inverse image of~$U$ under~$w$ is~$\A^k\setminus\Delta_k$, empty for~$k=1$. For~$k\ge2$, apply~$w^*\dashv w_*$ over~$U$. By finite base change the pulled-back source is a direct sum of copies of~$\Q_B[-p]$ pushed along closed embeddings~$\iota_\sigma$ of the form
\begin{equation*}
 B\hookrightarrow\A^k\setminus\Delta_k\,,\qquad
 (x,y)\longmapsto(z_1,\ldots,z_k)\,,\qquad z_\ell\in\{x,y\}\,.
\end{equation*}
Indeed in the topological fibre product every nonempty divisor must be assigned one of these two values, with the dimensions assigned to each summing to~$a,b$ respectively. On~$B$ the assignments are locally constant. Each uses both values and gives a separate copy even when two embeddings have the same image.

Here~$\sigma$ records an assignment. Each embedding has complex codimension~$k-2$, so the complex orientation identifies~$\iota_\sigma^!\Q$ with~$\Q_B[-2(k-2)]$. Adjunction gives the contribution of this copy to the space of morphisms as
\begin{equation*}
 H^{p-s-2(k-2)}(B,\Q)\,.
\end{equation*}
Since~$B\cong\C\times\C^*$ and the exponent is even, the only possible contribution is in degree zero. Such a class is detected by its restrictions to neighbourhoods, where we have proved vanishing. This proves the assertion over~$U$.
\end{proof}

\begin{lemma}\label{lem:gysin}
Each map~\eqref{eq:entry} factors through diagonal restriction
\begin{equation}\label{eq:gysin}
 e_*\Q_{\A^2}[-p]\longrightarrow
 \delta_{d*}\Q_{\A^1}[-p]\longrightarrow w_*\Q_{\A^k}[-s]\,.
\end{equation}
It vanishes unless~$p-s=2(k-1)$. In that case the second arrow is the pushforward by~$w$ of a scalar multiple of the small-diagonal Gysin map.
\end{lemma}
\begin{proof}
Write~$j_U\colon U\hookrightarrow S_d$ for the open inclusion. For~$E=e_*\Q_{\A^2}[-p]$, consider the localization triangle
\begin{equation*}
 j_{U!}j_U^*E\longrightarrow E\longrightarrow\delta_{d*}\delta_d^*E\longrightarrow j_{U!}j_U^*E[1]\,.
\end{equation*}
The composite from the first term to the target of~$f$ is zero by Lemma~\ref{lem:away} and adjunction. Exactness of~$\Hom(-,w_*\Q_{\A^k}[-s])$ on this triangle gives a factorization through the third term. Finite base change identifies this term with~$\delta_{d*}\Q_{\A^1}[-p]$, as in~\eqref{eq:matrix}.

Write~$\iota\colon\A^1\hookrightarrow\A^k$ for the small diagonal. Since every~$d^{(\ell)}$ is nonzero, the inverse image of the scalar line under~$w$ is exactly this diagonal. By finite base change~$w^*\delta_{d*}\Q_{\A^1}=\iota_*\Q_{\A^1}$. Adjunction first for~$w$ and then for~$\iota$ identifies the space of second arrows with
\begin{equation*}
 H^{p-s-2(k-1)}(\A^1,\Q)\,.
\end{equation*}
In degree zero the complex orientation gives the Gysin generator. Its adjoint is its pushforward since~$w\iota=\delta_d$. We only need existence of the factorization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hall}]
\emph{Possible lengths.}
Apply~$\Phi_{q_d}$ to~\eqref{eq:entry} and take ordinary sections. By~\eqref{eq:ts} and Proposition~\ref{prop:product} this computes the transported commutator in the transported PBW decomposition. Write~$r_{\mathrm{in}}=\epsilon_a+\epsilon_b$ and~$r_{\mathrm{out}}=\sum_{\ell=1}^k\epsilon_{d^{(\ell)}}$ for the numbers of nonresonant input and output factors. Proper exchange along~$e,w$ places the functions on the two scalar spaces. A factor of dimension~$d'$ contributes an extra degree~$\epsilon_{d'}$ by~\eqref{eq:plane} and Thom--Sebastiani. Equality of the two cohomological degrees requires~$p+r_{\mathrm{in}}=s+r_{\mathrm{out}}$. Combining this with Lemma~\ref{lem:gysin} gives
\begin{equation}\label{eq:count}
 r_{\mathrm{out}}=r_{\mathrm{in}}+2(k-1)\le k\,.
\end{equation}
In particular~$k\le2-r_{\mathrm{in}}$. This leaves just two possible lengths.

For~$k=1$ one needs~$r_{\mathrm{in}}=r_{\mathrm{out}}\le1$. The coefficient of diagonal restriction in~\eqref{eq:gysin} is read off on ordinary sections before deformation. Indeed at parameter zero all entries of length greater than one vanish on sections by the degree constraint. The singleton entries thus give exactly the bracket of~$\ga_0$, also recovering closure. If~$r_{\mathrm{in}}=0$ the cycles preserve restriction. If~$r_{\mathrm{in}}=1$ the restriction identifies the same quadratic Milnor line on input and output by~\eqref{eq:plane} and the calculation following it. This gives the bracket of~$\RR$ and its action on~$M$.

For~$k=2$ one needs~$r_{\mathrm{in}}=0$ and~$r_{\mathrm{out}}=2$. The output dimensions have opposite nonzero evaluations since the total evaluation is zero. In particular no commutator with two odd inputs has survived in either case. The odd generators therefore anticommute and their ordered products embed~$\extM$ by PBW. The remaining length-two part defines~$c(x,y)\in\Lambda^2 M$. Concretely one takes the corresponding entries of~\eqref{eq:gysin}, applies the quadratic cycles, identifies the two output Milnor lines by Thom--Sebastiani and multiplies in the exterior algebra. This describes~$c$ entirely in terms of undeformed relative maps and scalar quadratics. It vanishes on two index-zero inputs by Proposition~\ref{prop:model}.

\emph{Relations and ordered monomials.}
The cochain~$c$ is alternating and preserves the two gradings. The action of~$\RR$ on~$\extM$ is the commutator with its chosen lifts by the mixed relation and the derivation property. Jacobi for three such lifts gives
\begin{equation*}
 \sum_{\mathrm{cyclic}}\bigl(x\cdot c(y,z)-c([x,y]_{\RR},z)\bigr)=0\,,
\end{equation*}
which is the cocycle condition.

To see completeness of~\eqref{eq:relations}, order homogeneous bases with all odd letters first. In the algebra presented by these relations, straighten words by induction on length, then number of even letters, then number of inversions. Linear brackets reduce length and the quadratic correction reduces the number of even letters. Equal odd letters square to zero. The resulting spanning monomials have exactly the dimensions of the transported PBW spaces in each bidegree. The map from the presented algebra onto~$\BbbH_\mu$ is surjective by Section~\ref{sec:transport}. The finite bidegree counts of Proposition~\ref{prop:filtration} imply that the images of the ordered monomials are independent. Thus there are no further relations.

All odd generators belong to~$M$, so~$J$ is the ideal generated by~$M$. The relations never decrease the number of odd letters in straightening. Thus~$J^k$ has basis the ordered words with at least~$k$ odd letters. Passing to the associated graded drops exactly the correction in the even commutator. The resulting map from the smash product is bijective by the ordered bases, proving~\eqref{eq:smash}.
\end{proof}

In particular~$\BbbH_\mu/J^2\cong(\Q\oplus M)\mathbin{\#}U(\RR)$, where~$M^2=0$ in the first factor. The first possible obstruction to splitting occurs in~$J^2/J^3$.

\section{Splitting and Lie closure}\label{sec:obstruction}

A change of the even generators by exterior quadratics changes~$c$ by a coboundary. It is less clear whether an arbitrary algebra isomorphism can remove a nonzero class. We first recover the ideal~$J$ from multiplication alone. We then detect the obstruction in the quotient by its third power, even after forgetting parity.

\begin{lemma}\label{lem:intrinsic}
In~$\BbbH_\mu$ and in the split algebra~$\mathcal S$, the two-sided ideal generated by all square-zero elements is~$J$ and~$J_{\mathrm{sp}}$, respectively. The same holds for their images in the quotients by the third powers of these ideals.
\end{lemma}
\begin{proof}
In each case the indicated ideal is generated by the image of~$M$, by the presentation in Theorem~\ref{thm:hall} and the definition of~$\mathcal S$. Every element of~$M$ squares to zero. Conversely the quotient by this ideal is~$U(\RR)$, a domain since its PBW associated graded algebra is the symmetric algebra of the ordinary Lie algebra~$\RR$. Thus every square-zero element belongs to the ideal.
\end{proof}

\begin{proof}[Proof of the equivalences in Theorem~\ref{thm:obs}]
\emph{Removing a coboundary.}
Write~$T(x)$ for the chosen lift of~$x\in\RR$. If~$c=-\mathrm db$ for a bidegree-preserving linear map~$b\colon\RR\to\Lambda^2 M$, replace~$T(x)$ by~$T(x)+b(x)$. Two exterior elements of degree two commute and each commutes with~$M$. Thus the action is unchanged and the new correction is
\begin{equation*}
 c(x,y)+x\cdot b(y)-y\cdot b(x)-b([x,y]_{\RR})=0\,.
\end{equation*}
The new lifts satisfy the Lie relations, so they extend to a bigraded section by the universal property of~$U(\RR)$. Together with the odd generators they give a bigraded isomorphism from~$\mathcal S$. Indeed the map induces the identity in~\eqref{eq:smash} and the filtration is finite in each dimension vector. Any ordinary algebra isomorphism between~$\mathcal S$ and~$\BbbH_\mu$ induces an isomorphism modulo the third powers by Lemma~\ref{lem:intrinsic}.

\emph{Recovering parity modulo the cube.}
Suppose only that we have an ordinary algebra isomorphism
\begin{equation*}
 F\colon\mathcal S/J_{\mathrm{sp}}^3\xrightarrow{\ \sim\ }A\,,
 \qquad A=\BbbH_\mu/J^3\,.
\end{equation*}
Let~$p$ be the parity involution on~$A$, acting as~$+1$ on even elements and~$-1$ on odd elements. Let~$q$ be the involution transported by~$F$ from exterior parity on the source. By Lemma~\ref{lem:intrinsic}, $F$ carries the image of~$J_{\mathrm{sp}}$ onto~$K=J/J^3$. On~$K^i/K^{i+1}$ both involutions act by~$(-1)^i$ for~$0\le i\le2$, with~$K^0=A$, by~\eqref{eq:smash}. Thus for~$h=pq$ the endomorphism~$N=h-\mathrm{id}$ sends~$K^i$ into~$K^{i+1}$, so~$N^3=0$.

For~$t\in\Q$ put
\begin{equation*}
 h^t=\mathrm{id}+tN+\tfrac12 t(t-1)N^2\,.
\end{equation*}
For nonnegative integers~$t$ these are the usual powers. Multiplicativity on each pair of elements and the law~$h^t h^s=h^{t+s}$ are polynomial identities, so they hold for all rational~$s,t$. In particular~$g=h^{1/2}$ is an algebra automorphism. Since~$qhq=h^{-1}$, the same polynomial argument gives~$qgq=g^{-1}$. Therefore
\begin{equation*}
 gqg^{-1}=g^2q=p\,.
\end{equation*}
It follows that~$gF$ preserves parity. Transporting the standard inclusion of~$U(\RR)$ by~$gF$ and precomposing with the inverse of the induced quotient isomorphism gives a parity-preserving section of~$A\to U(\RR)$.

\emph{Extracting the class.}
A parity-preserving section of~$\BbbH_\mu\to U(\RR)$ also gives such a section after reduction. Let~$s\colon U(\RR)\to A$ be a parity-preserving section. Use~$T(x)$ also for the image of the chosen lift in~$A$. For~$x\in\RR$ the difference~$B(x)=s(x)-T(x)$ is even and belongs to~$K$. Since~$K/K^2$ is purely odd, we have
\begin{equation*}
 B(x)\in K^2=J^2/J^3\cong\Lambda^2 M\otimes U(\RR)\,.
\end{equation*}
The action by commutator with~$T(x)$ on this space is the tensor action, using the adjoint action on the enveloping factor, by~\eqref{eq:smash}. Products of two differences vanish in~$A$. Expanding~$[s(x),s(y)]=s([x,y]_{\RR})$ therefore gives
\begin{equation*}
 c(x,y)\otimes 1+x\cdot B(y)-y\cdot B(x)-B([x,y]_{\RR})=0\,.
\end{equation*}
Let~$\varepsilon\colon U(\RR)\to\Q$ be the augmentation, which sends every~$x\in\RR$ to zero. The map~$\mathrm{id}\otimes\varepsilon$ is~$\RR$-equivariant since~$\varepsilon$ kills commutators. Applying it gives~$c=-\mathrm db$ for~$b(x)=(\mathrm{id}\otimes\varepsilon)B(x)$. On a homogeneous input retain only the output of its own bidegree and extend linearly. The equation still holds since the bracket, action and~$c$ preserve bidegrees. This proves~$[c]=0$.
\end{proof}

The isomorphism~$F$ supplies the second involution in the argument. For a section alone we use parity to place~$B(x)$ in~$K^2$.

\paragraph{The four-vertex path.}
Take the oriented path~$1\to2\to3\to4$ and~$\mu=(1,-1,1,-1)$. We will exhibit a class in~$\BbbH_\mu/J$ that commutes with two degree-zero elements but has no lift of the same bidegree commuting with both of their degree-zero lifts. We write~$12,23,34,123,234$ for consecutive intervals, also denoting their dimension vectors with entries one on the interval and zero elsewhere. Choose a nonzero intrinsic BPS vector~$x_A$ for each interval~$A$, including the singletons. These have degree zero for even lengths and one for odd lengths. Since the positive roots in type~$A_4$ are precisely the intervals,~\eqref{eq:degree} and PBW show that all Hall degrees are nonnegative. A superscript on~$\BbbH_{\mu,d}$ denotes cohomological degree.

Let~$D_i$ be cup product by the first Chern class of the determinant of the vertex~$i$ bundle. Each is an even derivation of Hall multiplication, by additivity in a short exact sequence and the projection formula~\cite[Proposition~4.1]{Heis}. In dimension~$d$ one has
\begin{equation*}
 u=\sum_iD_i\,,\qquad [\partial,D_i]=d_i\,\mathrm{id}
\end{equation*}
by the tensor calculation of Lemma~\ref{lem:lower}.

\begin{lemma}\label{lem:interval}
The vectors~$D_2x_{23},D_3x_{23}$ form a basis of~$\BbbH_{\mu,23}^2$. For some~$\kappa\in\Q^*$,
\begin{equation}\label{eq:difference}
 (D_2-D_3)x_{23}=\kappa x_2x_3\,.
\end{equation}
\end{lemma}
\begin{proof}
Write~$a,b$ for the two arrow scalars and~$s,t$ for the loop scalars at~$2,3$. With paths composed from right to left the trace function in dimension~$23$ is
\begin{equation*}
 (t-s)ab+\tfrac12(t^2-s^2)
     =\tfrac12\bigl((t+ab)^2-(s+ab)^2\bigr).
\end{equation*}
Translation of the loop coordinates by~$ab$ is equivariant for~$G=(\C^*)^2$. The shifted cycles of the nondegenerate quadratic in the two translated coordinates contribute one class in degree two, cancelled by the shift~$[2]$ for the stack of dimension~$4-2=2$. The group acts trivially on the translated loop coordinates. The remaining arrow plane contracts equivariantly to zero. Consequently~$\BbbH_{\mu,23}$ is a free module of rank one over~$H^*(\DB G,\Q)=\Q[D_2,D_3]$, with the polynomial action given by cup product. Its generator has degree zero. Since~$x_{23}$ is nonzero of that degree it generates the module, and~$D_2x_{23},D_3x_{23}$ form the asserted basis.

The lowering operator sends each of the displayed basis vectors to~$x_{23}$. Their difference spans its kernel in degree two. The product~$x_2x_3$ lies in this kernel by Lemma~\ref{lem:lower} and is nonzero by the ordered intrinsic PBW basis, with the block of~$2$ placed first. This proves~\eqref{eq:difference}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obs} for~$A_4$]
The sums~$23+12$ and~$23+34$ are not roots. Hence~$x_{23}$ commutes with~$x_{12}$ and~$x_{34}$. Apply~$D_3$ to the first equality and~$D_2$ to the second. The absent vertex has zero determinant class, so
\begin{equation}\label{eq:twozero}
 [D_3x_{23},x_{12}]=[D_2x_{23},x_{34}]=0\,.
\end{equation}
By Corollary~\ref{thm:ranks},~$[x_3,x_{12}]=a'x_{123}$ and~$[x_2,x_{34}]=b'x_{234}$ for some~$a',b'\in\Q^*$, since the adjacent intervals concatenate and one input is resonant in each case. The sums for~$[x_2,x_{12}]$ and~$[x_3,x_{34}]$ are not roots, so those brackets vanish. Expanding the brackets with the product gives
\begin{equation*}
 [x_2x_3,x_{12}]=a'\,x_2x_{123}\,,\qquad
 [x_2x_3,x_{34}]=b'\,x_{234}x_3\,,\qquad a'b'\ne0\,.
\end{equation*}
Each product on the right is nonzero. Its factors are distinct odd PBW generators, and they anticommute by Theorem~\ref{thm:main}, so either order gives a nonzero multiple of a PBW word. By Lemma~\ref{lem:interval} and~\eqref{eq:twozero}, for~$y=\lambda D_2x_{23}+\rho D_3x_{23}$ we get
\begin{equation}\label{eq:centralizer}
 [y,x_{12}]=\lambda\kappa a'\,x_2x_{123}\,,\qquad
 [y,x_{34}]=-\rho\kappa b'\,x_{234}x_3\,.
\end{equation}
The simultaneous centralizer in~$\BbbH_{\mu,23}^2$ is zero. Taking~$\lambda=\rho=1$ gives~$y=u x_{23}$, whose commutator with~$x_{12}$ is nonzero in a dimension supporting no BPS descendants. This proves failure of Lie closure for the intrinsic descendants. To rule out other choices of generators, we need the simultaneous vanishing test in~\eqref{eq:centralizer}.

Modulo~$J$, the nonzero image of~$u x_{23}$ commutes with the images of~$x_{12}$ and~$x_{34}$ by~\eqref{eq:centralizer}. Nonvanishing of the image follows from Proposition~\ref{prop:filtration} for intrinsic singletons. The two degree-zero vectors have unique degree-zero lifts since~$J$ starts in positive cohomological degree in this example. A bigraded section would therefore give a nonzero simultaneous centralizer element in~$\BbbH_{\mu,23}^2$. This contradiction and the equivalences already proved show that~$[c]\ne0$ and exclude even a parity-preserving splitting.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obs} for~$A_3$]
Take~$1\to2\to3$ and~$\mu=(1,-1,1)$. Restrict the preceding calculation to dimensions with fourth coordinate zero. This gives exactly the three-vertex Hall algebra, since the stacks, trace functions, extension correspondences, Euler twist and first perverse step are unchanged. In dimension~$(1,2,1)$ there are no BPS descendants, yet the first identity in~\eqref{eq:centralizer} gives
\begin{equation*}
 [u x_{23},x_{12}]=\kappa a' x_2x_{123}\ne0\,.
\end{equation*}

Removing the fourth vertex leaves us free to choose a different lift commuting with~$x_{12}$. We will choose commuting lifts at every descendant index. The only resonant roots are~$12$ and~$23$. No sum of two of them, allowing repetition, is a root. Thus~$\RR$ is abelian and~$\BbbH_\mu/J\cong U(\RR)$ is a polynomial algebra with one generator in each bidegree~$(A,2j)$ for~$A\in\{12,23\}$ and~$j\ge0$. In each such bidegree the quotient is a line, since a product of two or more generators has larger total size. Write~$\pi$ for the quotient map and put~$i(12)=1$, $i(23)=3$. We claim that
\begin{equation}\label{eq:endpoints}
 \pi(u^j x_A)=\pi\bigl(2^jD_{i(A)}^j x_A\bigr)\ne0\,.
\end{equation}
Indeed~$\partial$ descends to the quotient by Proposition~\ref{prop:filtration}. Applying~$\partial^j$ to either side gives~$2^j j!\,\pi(x_A)$ by Lemma~\ref{lem:lower} and~$[\partial,D_{i(A)}]=\mathrm{id}$ in dimension~$A$. This is nonzero since~$J$ has no degree-zero part here. Hence~$\partial^j$ is injective on the line in question, proving~\eqref{eq:endpoints}.

The chosen endpoint lifts for different intervals commute. In fact the cup operators commute with each other, and~$D_1 x_{23}=D_3 x_{12}=0$. Their derivation property gives
\begin{equation*}
 [D_1^j x_{12},D_3^k x_{23}]
   =D_1^jD_3^k[x_{12},x_{23}]=0\,.
\end{equation*}
For two lifts on the same interval~$A$, restrict to its two vertices. In Theorem~\ref{thm:hall} the even generators there have dimension~$A$ and the odd generators have the two simple dimensions. The even generators act trivially on the odd ones since adding~$A$ to either simple dimension gives no root. Their mutual commutators vanish as well, since~$2A$ is neither a root nor a sum of two simple dimensions. The resulting algebra is the tensor product of a polynomial algebra and an exterior algebra, so its even elements commute. Consequently the assignment~$\pi(u^j x_A)\mapsto 2^jD_{i(A)}^j x_A$ extends to a bigraded section by~\eqref{eq:endpoints}.
\end{proof}

\section{Dependence on the deformation parameter}\label{sec:params}

For a fixed quiver the support of a quotient determines the isomorphism type of the entire Hall algebra. The issue in constructing the isomorphism is to match the quadratic terms of Theorem~\ref{thm:hall} when the two parameters take different nonzero values.

\begin{proof}[Proof of Theorem~\ref{thm:params}]
\emph{Detecting resonance.}
A bigraded isomorphism preserves dimension vectors. Any isomorphism preserving dimension vectors carries~$J_\mu$ onto~$J_\nu$ by Lemma~\ref{lem:intrinsic}, so the two quotients have the same support. For~$a_{Q,d}(1)>0$ we have
\begin{equation}\label{eq:quotientsupport}
 (\BbbH_\mu/J_\mu)_d\ne0
 \quad\Longleftrightarrow\quad
 \mu(d)=0\,.
\end{equation}
Indeed every word in~$U(\RR)$ has resonant dimension by additivity. Conversely, in a resonant dimension on BPS support the nonzero space~$\g_{0,d}$ lies in~$\RR$ and injects into~$U(\RR)$ by PBW. By~\eqref{eq:quotientsupport}, equality of quotient supports implies~\eqref{eq:resonances}.

\emph{Comparing the generators.}
Conversely suppose~\eqref{eq:resonances} holds. Use the same undeformed ordered PBW maps, projections and tensor splittings for both parameters. Identify the resonant generators by the identity. For every pair~$(h,h')=(\mu(d),\nu(d))$ of nonzero evaluations on a generator dimension choose~$\tau\in\C^*$ with~$h'=h\tau^2$. Choose once for each pair of evaluations, using the same~$\tau$ for~$(-h,-h')$ whenever it occurs. This is possible because both pairs have the same ratio~$h'/h$. Use pullback by~$z\mapsto\tau z$ to identify the Milnor line for~$hz^2/2$ with the one for~$h'z^2/2$, in all blocks with this pair of evaluations. This is a rational linear isomorphism, since it is induced on reduced cohomology by an isomorphism of two-point fibres.

For singleton outputs of~\eqref{eq:gysin} the identifications preserve the bracket and the action. Indeed in the mixed case the output has exactly the same evaluation pair as the nonresonant input, and diagonal restriction preserves its Milnor generator as in Proposition~\ref{prop:model}.

\emph{Comparing the quadratic terms.}
It remains to compare the two-factor entries of~$c$. By~\eqref{eq:count} both inputs are resonant and the two output evaluation pairs are opposite. Fix a factorization~\eqref{eq:gysin} before varying the parameter. Its restriction arrow acts as the identity on constant sections for both parameters, since the functions on the input plane and on the diagonal vanish. By proper exchange for~$w$, the second arrow is computed on the output plane by applying cycles to the diagonal Gysin map. The two functions there are
\begin{equation*}
 \tfrac12 h(z_1^2-z_2^2)\,,\qquad
 \tfrac12 h'(z_1^2-z_2^2)\,.
\end{equation*}
Simultaneous multiplication by~$\tau$ pulls the first function back to the second. It preserves the diagonal and its complex normal orientation, hence the Gysin map. On the diagonal it acts trivially on ordinary constant cohomology. On the output cycles it induces precisely the two chosen Milnor-line identifications by naturality of Thom--Sebastiani. This calculation takes place after proper exchange on the scalar spaces and needs no coordinate change on the ambient representation stack. If two choices of the second arrow in~\eqref{eq:gysin} differ, their difference vanishes after precomposition with the first arrow. Applying cycles and taking sections preserves this equality for either parameter.

Thus every two-factor entry agrees under the proposed identifications, including the graded symmetrizations. Entries of length greater than two vanish by~\eqref{eq:count}. The generator identifications and their inverses respect the presentations of Theorem~\ref{thm:hall}, proving the claimed bigraded isomorphism.
\end{proof}

\paragraph{The bigraded Hilbert series.}
Equality of the bigraded Hilbert series also implies isomorphism in this family. To see this, we recover~\eqref{eq:resonances} from the dimensions of the homogeneous components, without using the product. Argue by induction on~$|d|$, starting with~$|d|=1$. In dimension~$d\ne0$ every PBW word of length at least two uses only factors of smaller total size. Inductively their graded dimensions are known from the graded dimensions of the singleton spaces in those smaller dimensions by taking graded symmetric powers. Subtraction thus recovers the graded dimensions of
\begin{equation*}
 \bigoplus_{j\ge0}\g_{0,d}[-2j-\epsilon_d]\,.
\end{equation*}
All subtractions are finite in each bidegree as in Proposition~\ref{prop:filtration}. When~$a_{Q,d}(1)>0$ this space is nonzero and concentrated in parity~$\epsilon_d$, so its parity detects resonance. Now apply Theorem~\ref{thm:params}.

\begin{corollary}\label{cor:bell}
Fix an orientation of~$A_n$ with vertices labelled~$1,\ldots,n$ along the path. Up to isomorphism preserving dimension vectors, the algebras~$\BbbH_\mu$ are classified by the set partitions of~$\{0,\ldots,n\}$. In particular their number is the Bell number~$B_{n+1}$.
\end{corollary}
\begin{proof}
Put~$s_0=0$ and~$s_i=\sum_{k=1}^i\mu_k$ for~$1\le i\le n$. The dimensions on BPS support are the intervals. For~$0\le i<j\le n$ the interval from~$i+1$ to~$j$ is resonant precisely when
\begin{equation*}
 \mu_{i+1}+\cdots+\mu_j=s_j-s_i=0\,.
\end{equation*}
By Theorem~\ref{thm:params} two parameters give isomorphic algebras in the stated sense exactly when equality of their partial sums defines the same partition. Every partition occurs. Assign distinct complex numbers to its blocks, assigning zero to the block containing~$0$. Let~$s_i$ be the value assigned to the block containing~$i$ and set~$\mu_i=s_i-s_{i-1}$ for~$1\le i\le n$.
\end{proof}

\paragraph{A sufficient condition for nonsplitting.}
For the orientation~$1\to\cdots\to n$, suppose five consecutive indices~$i,\ldots,i+4$ in the partition of Corollary~\ref{cor:bell} alternate between two distinct blocks. Then~$\BbbH_\mu$ does not split. In fact, the four vertices~$i+1,\ldots,i+4$ have parameters~$(t,-t,t,-t)$ with~$t\ne0$. Multiplication of the parameter by~$1/t$ preserves all resonances on this subquiver. By Theorem~\ref{thm:params} its Hall algebra is bigradedly isomorphic to the four-vertex example of Theorem~\ref{thm:obs}.

Restricting the full algebra to dimensions supported on those four vertices gives exactly the Hall algebra of that subquiver, as in the three-vertex calculation. The same restriction identifies the odd ideals, since the dimension vector of each factor in a homogeneous product is bounded componentwise by the total dimension vector. A bigraded section for the full algebra would therefore restrict to one for the four-vertex algebra, contradicting Theorem~\ref{thm:obs}. Thus the full algebra cannot be isomorphic to its split model even as an ordinary associative algebra.

\clearpage
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6.3 Astra) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup
\small
\pdfbookmark[1]{References}{refs}

\endgroup
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}